\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[dvipsnames]{xcolor}
\definecolor{ink}{HTML}{253F54}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\Irr}{Irr}
\allowdisplaybreaks[2]
\newcommand{\moritaRepo}{https://github.com/sebastienpalcoux/morita-fib-hecke-a3}
\newcommand{\certRevision}{37ad8303bc0f302be501875422bcbc96829ed701}
\newcommand{\repofile}[2]{\href{\moritaRepo/blob/main/#1}{#2}}
\newcommand{\certfile}[2]{\href{\moritaRepo/blob/\certRevision/certificates/#1}{#2}}
\newcommand{\certdir}[1]{\href{\moritaRepo/tree/\certRevision/certificates}{#1}}
\newcommand{\ranksevendata}[1]{\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/552cfaf78b7529f456b0158127eea942f0ec348c/manuscripts/rank7/noncommutative/certificates}{#1}}
\hypersetup{pdftitle={The Morita class of the Fibonacci Hecke category of type A3},
            pdfauthor={Huixuan He, Zhengwei Liu, Sebastien Palcoux}}
\title{The Morita class of the Fibonacci Hecke category of type $A_3$}
\author{Huixuan He, Zhengwei Liu, and Sebastien Palcoux\\[.5em]
  \parbox[t]{.91\textwidth}{\centering\small\itshape
    GPT-6.2 Astra assisted with the research and preparation of this manuscript.\\
    Complete human verification is pending.}}
\date{}
\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
We classify the complex fusion categories categorically Morita equivalent to the positive Fibonacci Hecke category of type $A_3$ and to the exceptional rank-seven subfactor even category. There are seven tensor equivalence classes. Their ranks are $7,7,8,8,12,12,24$, and their Grothendieck rings are pairwise nonisomorphic as based rings. The Hecke category has eleven equivalence classes of indecomposable semisimple module categories. Its Brauer--Picard group has order two, and the endpoint exchange of $A_3$ identifies the four pairs with equivalent duals. In particular the two exceptional subfactor even parts are tensor equivalent. We give algebra or induction models for all seven categories, determine their simple Frobenius--Perron dimensions, and provide \certdir{exact certificates} for the graph enumerations and algebra constructions.
\end{abstract}
\section{Introduction}
Put $\phi=(1+\sqrt5)/2$. He and Liu's positive Fibonacci Hecke category $\mathcal H=\mathcal C_0(A_3)$ is generated by three self-dual simples $Y_1,Y_2,Y_3$ satisfying $Y_i^2\simeq 1\oplus Y_i$. Its $24$ simples $Y_w$ have dimension $\phi^{\ell(w)}$ for $w\in S_4$. A reduced word $i_1\cdots i_k$ in the adjacent transpositions specifies the simple $Y_{i_1}\cdots Y_{i_k}$, which we also denote by $[i_1\cdots i_k]$ \cite[Theorem~1.3]{HL}. The diagram involution $\sigma$ exchanges $Y_1$ and $Y_3$.

A second category of the same Frobenius--Perron dimension $D=540+240\sqrt5$ is the principal even category $\mathcal C_*$ of the index-$\phi^4$ subfactor of \cite[Theorem~7.1]{Rank7}. Both its even parts are unitary categorifications of the unique nonintegral noncommutative rank-seven Grothendieck ring $R$ of a complex fusion category. Order its simples $1=X_0,X_1,\ldots,X_6$ as in \cite[Appendix~A]{Rank7}. They have dimensions
\begin{equation}\label{eq:dimensions}
(1,\ 1+3\phi,\ 1+3\phi,\ 2+3\phi,\ 2+3\phi,\ 3+6\phi,\ 8+12\phi).
\end{equation}
The two smallest nonunit objects generate $R$. The convention $X_1X_2=X_4+X_6$ fixes the labels once $X_1$ is chosen. Duality exchanges $X_3,X_4$ and fixes the other five labels. The class of $X_6$ is central. The centers of $\mathcal H$ and of every pseudo-unitary categorification of $R$ have the same modular data \cite[Theorem~9.3]{Rank7}. The question in \cite[\S1]{Rank7} asks for a braided equivalence of centers for $\mathcal C_*$.

\begin{theorem}[Morita classification]\label{thm:classification}
There are exactly seven tensor equivalence classes of complex fusion categories categorically Morita equivalent to $\mathcal C_*$. These form the Morita class of $\mathcal H$. Table~\ref{tab:census} gives one representative for each class, and its Grothendieck ring distinguishes it from every other entry. Up to $\mathcal H$-module equivalence, there are exactly eleven indecomposable finite semisimple $\mathcal H$-module categories.
\end{theorem}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}rrrcp{.48\linewidth}@{}}
\toprule
\multicolumn{1}{c}{Module rank}&\multicolumn{1}{c}{Count}&\multicolumn{1}{c}{Dual rank}&$|\mathrm{Inv}|$& Representative of the dual\\\midrule
2&2&7&1& The principal exceptional even category $\mathcal C_*$\\
4&2&8&2& Bimodules over $1\oplus X_5$ in $\mathcal C_*$\\
8&2&8&1& Dual of the induced rank-two $A_2$ module\\
10&1&7&1& Bimodules over $1\oplus[2132]\oplus[12321]$ in $\mathcal H$\\
12&1&12&1& Dual induced from the regular Fibonacci bimodule on the endpoint parabolic\\
16&2&12&2& Dual induced from the odd part of the $2D2$ subfactor on an adjacent parabolic\\
24&1&24&1& The Fibonacci Hecke category $\mathcal H$\\
\bottomrule
\end{tabular}
\caption{The Morita class. Module rank and count refer to $\mathcal H$. The last three columns refer to its Morita dual. A count of two means that the endpoint exchange interchanges two inequivalent modules with tensor equivalent duals.}\label{tab:census}
\end{table}

\begin{theorem}\label{thm:main}
The principal even category $\mathcal C_*$ is Morita equivalent to $\mathcal H$. Their Drinfeld centers are braided tensor equivalent. The dual even category of the subfactor is tensor equivalent to $\mathcal C_*$.
\end{theorem}

The exceptional rank-seven entry has a noncommutative Grothendieck ring. The second rank-seven entry has a commutative one. At ranks eight and twelve the numbers of invertible objects distinguish the pairs. Proposition~\ref{prop:all-profiles} gives the full dimension multisets. Appendix~\ref{sec:second-generator} realizes the equivalence of the two even categories by exchanging the minimum odd generators in the flat connection.

Our starting point is the full center of a module category. The induced unit determines its rank and the rank of its dual, but several numerical possibilities require obstructions and individual actions may admit different lifts. We obtain the initial Morita equivalence by constructing an algebra on $1\oplus X_6$ in the flat connection of the subfactor. We enumerate the three Fibonacci actions on simple module objects and identify all modules induced from parabolics using Grossman's classification for $2D2$ \cite{Grossman2D2}. The other module categories are determined by two small algebra calculations and by composing simple module functors between them. The proof of Theorem~\ref{thm:classification} is collected at the end of Section~\ref{sec:finish}.

All fusion categories are over $\mathbb C$ and all module categories are finite semisimple. We use opposite composition for the Morita dual, as in \cite[Definition~7.12.17]{EGNO}. An algebra $A$ is connected if $\dim\operatorname{Hom}(1,A)=1$ and separable if its multiplication splits as an $A$-bimodule map. A commutative separable algebra in a braided category is \'etale. We write $[V:x]$ for the multiplicity of $x$ in $V$. For centers we use the positive spherical structure and normalized matrices $S,T$. In the common $29$-label datum the unit has label $0$.

\begingroup\small
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.0em}}
\makeatother
\tableofcontents\endgroup
\section{Rank-two modules over the Hecke category}\label{sec:heckemorita}
\begin{proposition}\label{prop:heckemorita}
Let $\mathcal M$ be an indecomposable semisimple $\mathcal H$-module category. Its Morita dual has the exceptional rank-seven Grothendieck ring if and only if $\mathcal M$ has rank two. Such a module category exists if and only if the object
\[
 A=\bigoplus_{w\in S_4} b_{\ell(w)}Y_w,\qquad
 (b_0,b_1,b_2,b_3,b_4,b_5,b_6)=(1,0,1,1,2,3,5)
\]
admits a connected separable algebra structure. For each such multiplication the Morita dual is the category of $A$-bimodules in $\mathcal H$.
\end{proposition}

\begin{proof}
For an indecomposable $\mathcal H$-module category $\mathcal M$, write $\mathcal D$ for its Morita dual, using opposite composition on module endofunctors as in \cite[Definition~7.12.17]{EGNO}, and $v$ for the multiplicity vector of $I_{\mathcal D}(1)$ transported to $\mathcal Z(\mathcal H)$ by the induced equivalence of centers. Here $I$ is right adjoint to the forgetful functor. Write $h$ for the vector of $I_{\mathcal H}(1)$. By \cite[Theorem~2.13 and Remark~2.19]{Ostrik},
\[
 \operatorname{rank}\mathcal M=h\cdot v,\qquad
 \operatorname{rank}\mathcal D=v\cdot v.
\]
The nonzero entries of $v$ are the degrees of the irreducible representations of $K_0(\mathcal D)\otimes_{\mathbb Z}\mathbb C$. The Morita dual is pseudo-unitary by \cite[Remark~2.19]{Ostrik}. The induced equivalence of centers preserves their unique positive spherical structures. By \cite[Theorem~2.5 and Proposition~2.8]{Ostrik}, $Sv=Tv=v$ and $v_0=1$. These statements include $v=h$ for the regular module category.

The \certfile{modular_datum.json}{common modular datum} in \cite[Appendix~B]{Rank7} has exactly seven twist-one labels, in the order $0,1,2,3,4,9,10$. On these columns, row $1$ of $S$ is the quadratic conjugate of row $0$. Thus $v_1=(Sv)_1=1$. The irrational part of $(Sv)_0=1$ now gives $v_9=v_{10}$. Put $a=v_2$, $c=v_3$, $y=v_4$ and $z=v_9$. Rows $2$ and $0$ give $4a=2+3a-y$ and $5a+4c+y+4z=14$, respectively. Hence the seven entries are
\[
 (1,1,a,c,2-a,3-a-c,3-a-c),\qquad
 0\le a\le2,\quad 0\le c\le3-a.
\]
In this range only $(a,c)=(0,0)$ gives squared norm $24$, so $h=(1,1,0,0,2,3,3)$. The pairs of squared norm seven are $(1,1)$ and $(2,1)$. The first has all entries one, hence gives a commutative Grothendieck ring. The second has $v=(1,1,2,1,0,0,0)$ and $h\cdot v=2$. Conversely, $h\cdot v=2$ forces $2-a=3-a-c=0$, so the dual has rank seven and a noncommutative Grothendieck ring. Its Frobenius--Perron dimension is $D$ by Morita invariance \cite[Corollary~8.14]{ENO}, so the rank-seven classification \cite[Theorem~1.1]{Rank7} identifies its ring with $R$.

It remains to identify the algebra object. Each simple Coxeter generator $Y_s$ acts on a rank-two module category by a symmetric nonnegative integral matrix $N_s$ satisfying $N_s^2=I+N_s$. Its characteristic polynomial is $t^2-t-1$, so its diagonal entries are $0,1$ in some order and its off-diagonal entries are one. The common positive module dimension vector \cite[Proposition~3.4.4]{EGNO} fixes the same order for all three generators. With the smaller simple $m$ first, their common matrix is
\[
 P=\begin{pmatrix}0&1\\1&1\end{pmatrix}.
\]
A reduced expression for $w$ therefore gives the action $P^{\ell(w)}$. The internal endomorphism algebra of $m$ has $Y_w$-multiplicity $(P^{\ell(w)})_{00}=b_{\ell(w)}$. It is connected since $m$ is simple, and its right modules recover $\mathcal M$ by \cite[Theorem~7.10.1]{EGNO}. Its bimodule category is semisimple by \cite[Theorem~2.16]{ENO} and \cite[Remark~7.12.5]{EGNO}, so the multiplication splits as a bimodule map.

Conversely, composing $\FPdim:K_0(\mathcal H)\to\mathbb Z[\phi]$ with $\phi\mapsto P$ gives a ring representation $\rho$, since $P^2=I+P$ and $\FPdim(Y_w)=\phi^{\ell(w)}$. Let $e_0,e_1$ be the two coordinate vectors and put $p_w=P^{\ell(w)}e_0$. For any connected separable multiplication on the displayed object $A$, adjunction gives
\[
 \dim\operatorname{Hom}_A(Y_u\otimes A,Y_v\otimes A)
 =\dim\operatorname{Hom}_{\mathcal H}(Y_v^*\otimes Y_u,A)
 =p_v^{\mathsf t}p_u.
\]
Indeed, the multiplicity functional defined by $A$ is the $(0,0)$ entry of $\rho$, and $\rho(Y_v^*)=\rho(Y_v)^{\mathsf t}$. Since $p_e=e_0$ and $p_s=e_1$, the free modules $A$ and $Y_s\otimes A$ are distinct simples. Their multiplicities in $Y_w\otimes A$ are the coordinates of $p_w$. The squares of these multiplicities already sum to $p_w^{\mathsf t}p_w$, the dimension of its endomorphism algebra. Thus no other simple occurs in a free module. Every simple right $A$-module is a summand of a free module, so the rank is two. The description of the Morita dual by bimodules proves the last assertion.
\end{proof}

The matrix $P$ is also the fusion matrix of the nonunit simple $\tau$ of the Fibonacci category. A tensor functor from $\mathcal H$ to that category would send each $Y_s$ to $\tau$ by dimension, inducing the rank-two action on its regular module category. Right multiplication by $\tau$ would then be a module endofunctor satisfying $R_\tau^2\simeq 1\oplus R_\tau$. Its dimension would be $\phi<2$, so it would be simple in the dual. Formula~\eqref{eq:dimensions} lists no simple of that dimension. Hence there is no tensor functor from $\mathcal H$ to the Fibonacci category.

\begin{corollary}\label{cor:twoheckemodules}
The category $\mathcal H$ has at least two inequivalent indecomposable module categories of rank two. In particular, the object $A$ in Proposition~\ref{prop:heckemorita} admits two connected separable algebra structures with inequivalent $\mathcal H$-module categories of right modules.
\end{corollary}

\begin{proof}
By the Morita equivalence proved in Section~\ref{sec:witness}, there is an $\mathcal H$-module category $\mathcal M$ whose Morita dual is the principal even category. Transport the subfactor bimodule category between the two even parts across this equivalence. This gives a second $\mathcal H$-module category $\mathcal N$ whose Morita dual is the dual even part \cite[proof of Proposition~7.12.18]{EGNO}. Both even parts have the exceptional ring, so Proposition~\ref{prop:heckemorita} gives $\operatorname{rank}\mathcal M=\operatorname{rank}\mathcal N=2$.

Under this transport the basic subfactor bimodule gives a simple $\mathcal H$-module functor $F:\mathcal M\to\mathcal N$. With $F^*$ its adjoint, the composite $F^*F$ corresponds to the principal canonical object $1\oplus X_1$. If an $\mathcal H$-module equivalence $U:\mathcal N\to\mathcal M$ existed, $Y=UF$ would be a simple endofunctor of $\mathcal M$ with $(UF)^*(UF)\simeq F^*F$. Its Frobenius--Perron dimension in the dual would satisfy
\[
 \FPdim(Y)^2=1+\FPdim(X_1)=2+3\phi=\phi^4 .
\]
Formula~\eqref{eq:dimensions} lists no simple of dimension $\phi^2$. Thus $\mathcal M$ and $\mathcal N$ are inequivalent. The last assertion follows by taking the internal endomorphism algebra of the smaller simple in each module category.
\end{proof}

\section{Identification of the rank-twenty-four dual}\label{sec:exceptionalmorita}
\begin{theorem}\label{thm:heckedual}
Let $\mathcal C$ be a pseudo-unitary categorification of the exceptional rank-seven ring. For an indecomposable semisimple $\mathcal C$-module category, its Morita dual is tensor equivalent to $\mathcal H$ if and only if the module category has rank two.
\end{theorem}
\begin{proof}
If the dual is $\mathcal H$, the inverse Morita bimodule has rank two by Proposition~\ref{prop:heckemorita}. Passing to the inverse bimodule preserves the number of simples.

\smallskip\noindent\emph{Central restrictions for a rank-two module.}
Let $\mathcal M$ be a rank-two $\mathcal C$-module category with Morita dual $\mathcal D$. Identify the centers via the positive ribbon structures and write $m_i=[I_{\mathcal D}(1):Z_i]$. The fixed-vector calculation in Proposition~\ref{prop:heckemorita} uses only the normalized matrices $S,T$, which agree for $\mathcal Z(\mathcal C)$ and $\mathcal Z(\mathcal H)$. The restriction multiplicities in \cite[Theorem~8.1]{Rank7} give $(1,1,2,1,0,0,0)$ for the vector of $I_{\mathcal C}(1)$. Its scalar product with $m$ is $2$, so $2a+c=0$ in the notation of the proposition. Hence $m=(1,1,0,0,2,3,3)$ on the seven twist-one labels and $\mathcal D$ has rank $m\cdot m=24$.

Let $L_{ix}=[F_{\mathcal D}(Z_i):x]$, and let $L'$ denote $L$ with its unit column $m$ removed. By adjunction and the projection formula
$I_{\mathcal D}F_{\mathcal D}(Z_j)\cong Z_j\otimes I_{\mathcal D}(1)$,
the row Gram matrix of $L$ is the fusion matrix of the self-dual $I_{\mathcal D}(1)$. The Verlinde formula and $Sm=m$ give
\[
 H=L'L'^{\mathsf t}
   =S\,\operatorname{diag}(m_k/S_{0k})\,S^*-mm^{\mathsf t}.
\]
Take $J=(11,9,19,15)$ in the labeling of \cite[Appendix~B]{Rank7}. The exact matrix has
\[
 G=H_{J,J}=\begin{pmatrix}
 3&0&4&1\\0&6&1&10\\4&1&27&14\\1&10&14&31
 \end{pmatrix},\qquad
 H=VGV^{\mathsf t},\qquad V=H_{*,J}G^{-1}.
\]
Here $V_J=I_4$. These identities follow by \certfile{rank_two_dual.py}{substitution} from the \certfile{modular_datum.json}{entries of $60S$} in \cite[Appendix~B]{Rank7}. Since $L'$ and $L'L'^{\mathsf t}$ have the same column space, each nonunit column is $V(r,s,t,u)^{\mathsf t}$ for its four nonnegative integer pivot entries. The only row of $V$ imposing any further sign condition is $(0,-1,1,1)$, so $s\le t+u$. With $q_i=S_{0i}$, the dimension formula $d_x=\sum_i q_i L_{ix}$ follows from $\dim I_{\mathcal D}(x)=D d_x$. Applying this and the second-indicator formula $\nu_2(x)=\sum_i q_i\theta_i^2L_{ix}$ \cite[Theorem~4.1]{NgS} to $V$ gives
\[
 d_x=(r-s+t+u)+(r+2t+u)\phi,\qquad \nu_2(x)=r+s.
\]
Thus both dimension coefficients are nonnegative. A zero $\phi$-coefficient forces $r=t=u=s=0$, so every nonunit simple has dimension at least $\phi$. The second indicator of a simple gives $r+s\le1$. Since $V_{i^*,*}=V_{i,*}$, dual simples have identical columns. Those with $r=s=0$ are not self-dual, so their columns have even multiplicities.

The $23$ nonunit pivot columns $v$ satisfy $\sum vv^{\mathsf t}=G$. Exactly three begin with $(1,0)$, six with $(0,1)$, and seven dual pairs with $(0,0)$. The remaining coordinates are bounded by $0\le t,u\le5$. The first group has $(\sum t,\sum u)=(4,1)$, and the second has $(\sum t,\sum u)=(1,10)$. \certfile{rank_two_dual.py}{Enumerate the three groups} as multisets, retaining $s\le t+u$, nonzero columns, and $(\sum t^2,\sum tu,\sum u^2)=(27,14,31)$ after including each pair twice. For $k$ simples of dimension $\phi$, the counts are
\[
 \begin{array}{c|rrrrr}
 k&0&1&2&3&4\\\hline
 \text{Gram factorizations}&1&3&7&6&2\\
 \text{after the product and pairing tests below}&0&0&2&2&0
 \end{array}
\]
In the single case $k=0$, the nonunit dimensions belong to
$\{2\phi,1+2\phi,2+3\phi,3+5\phi,4+6\phi\}$ and $2\phi$ occurs. A simple $x$ of that dimension would require $d_x^2-1=3+4\phi$ to be a sum of these dimensions, which is impossible by comparing the two coefficients.

Every simple $x$ of dimension $\phi$ has pivot entries $(0,1,0,1)$ and second indicator one. Thus $x^2=1+y$ with $y$ simple of dimension $\phi$. Frobenius reciprocity gives $x\subset yx$, leaving a summand of dimension one, so $y=x^*=x$. Distinct simples of dimension $\phi$ have simple product of dimension $\phi^2$, since the unit does not occur and $2\phi>\phi^2$. The symmetric left fusion matrix of $x$ satisfies $N_x^2=I+N_x$. Its diagonal equations give exactly one off-diagonal $1$ per row, and its off-diagonal equations put exactly one loop on each matched pair. The two dimensions of every pair are therefore $e,\phi e$. For each remaining profile, require a dimension $\phi^2$ if $k\ge2$ and partition the whole spectrum into such pairs. This last test is exact by successively removing copies of $(a,b)$ and $(b,a+b)$ in increasing order of $2a+3b$, writing $e=a+b\phi$. In the four surviving profiles, three have exactly $22$ algebraic-unit dimensions. The fourth has only algebraic units and has multiplicities $(1,3,5,6,5,3,1)$ at $\phi^j$ for $0\le j\le6$. Here algebraic units are counted using the field norm $N(a+b\phi)=a^2+ab-b^2$.

\smallskip\noindent\emph{Identifying the dual category.}
Each $\phi$-dimensional simple generates a positive Fibonacci subcategory. Indeed, the fusion rule was just proved, and the pseudo-unitary structure restricts to a spherical structure of dimension $\phi$ on its generator \cite[\S2.1 and \S15.3]{HL}.

Write $d_z=\FPdim(z)$ for $z$ simple in $\mathcal D$, and choose two distinct Fibonacci generators. By \cite[Corollary~1.7]{HL}, their
fusion subcategory $\mathcal P$ has type $A_1\sqcup A_1$ or $A_2$.
Write $m=2$ or $3$, respectively, for the length of the braid relation.
Decompose the simples of $\mathcal D$ into indecomposable left
$\mathcal P$-module components. For each component $O$,
\[
 r(O)=\frac{\sum_{z\in O}d_z^2}{\FPdim(\mathcal P)}
 \quad\text{is an algebraic integer}
 \qquad\cite[Remark~8.17]{ENO}.
\]
As above, each generator acts by a matching, with a loop at the larger of each pair of dimensions.

Consequently each $O$ is an alternating cycle of even length $n$ in the
two matchings, allowing parallel edges for $n=2$. If $n>2m$, an
alternating word of length $m$ reaches a vertex at distance $m$ that
the opposite word cannot reach. Thus $n\le 2m$. Write the dimensions
around the cycle as $u\phi^{h_j}$ with $\min h_j=0$. The following
table lists the \certfile{rank_two_dual.py}{possible sorted exponents}. To reproduce it, for each
even $2\le n\le 2m$ take the partial sums of each length-$n$ sequence
of $\pm1$ with sum zero, starting at zero and omitting the repeated
endpoint. Subtract the minimum. Color the edge from $j$ to $j+1$
modulo $n$ by $j\bmod 2$. In the matrix of its color put one in both
edge entries and in the diagonal entry at the higher endpoint, with
all other entries zero. Retain the sequence exactly when the two
alternating matrix products of length $m$ agree.
\[
\begin{array}{c|ccc}
   & n=2 & n=4 & n=6 \\ \hline
 A_1\sqcup A_1 &(0,1)&(0,1,1,2)&--\\
 A_2 &(0,1)&(0,0,1,1)&(0,1,1,2,2,3)
\end{array}
\]
If the dimensions in $O$ are algebraic units, so is $u$. In the first
row $n=2$ would give $r(O)/u^2=1/(2+\phi)$. In the second row
$n=2,4$ would give $1/(4\phi^2),1/(2\phi^2)$, respectively. None
is an algebraic integer, as their field norms show. Thus every such
component has the dimension profile of the regular module scaled by
$u$. Since $\phi$ is an algebraic unit, a component containing one
simple of algebraic-unit dimension consists entirely of such simples.
In particular, the number of simples
whose dimensions are algebraic units is divisible by $4$ or $6$
according to the type of $\mathcal P$. This excludes the three profiles
with exactly $22$ such simples.

The remaining profile has $1,3,5,6,5,3,1$ simples of dimensions
$\phi^k$ for $0\le k\le6$. The three Fibonacci generators generate
a subcategory $\mathcal B$ of type $A_1^3$, $A_2\sqcup A_1$, or
$A_3$ by \cite[Corollary~1.7]{HL}. The first case is impossible.
The field norm of $D/(2+\phi)^3$ is $3600/125$, contrary to
\cite[Proposition~8.15]{ENO}.

Suppose $\mathcal B$ has type $A_2\sqcup A_1$, and take its
type-$A_2$ factor for $\mathcal P$. The regular $\mathcal P$-profile
has exponent polynomial $p(t)=1+2t+2t^2+t^3$. The exponent polynomial
of $\mathcal D$ is $p(t)(1+t+t^2+t^3)$, so the four
$\mathcal P$-components have minimum dimensions $1,\phi,\phi^2,\phi^3$.
The first two form $\mathcal B$ by the product decomposition
\cite[Proposition~7.1]{HL}. If either remaining component of minimum
$\phi^k$ were a whole $\mathcal B$-component, its ratio of squared
dimensions to $\FPdim(\mathcal B)$ would be
$\phi^{2k}/(2+\phi)$, violating \cite[Remark~8.17]{ENO}.
They therefore form a single $\mathcal B$-component $O$ with
$\sum_{y\in O}d_y^2/\FPdim(\mathcal B)=\phi^4$.

Take its simple $z$ of least dimension $\phi^2$.
The $\mathcal B$-internal end $[z,z]_{\mathcal B}$ is the sum of the
$\mathcal B$-constituents of $zz^*$ with their multiplicities. Its
dimension is $d_z^2\FPdim(\mathcal B)/\sum_{y\in O}d_y^2$.
Indeed, the regular element $\sum_{b\in\Irr(\mathcal B)}d_b[b]$
acts on $O$ by $\FPdim(\mathcal B)$ times the orthogonal projection
onto the line spanned by $(d_y)_{y\in O}$. Its diagonal entry at $z$ gives the
stated dimension by Frobenius reciprocity. Hence $[z,z]_{\mathcal B}=1$.
Every remaining summand of $zz^*$ lies outside $\mathcal B$ and has
dimension $\phi^k$ with $k\ge2$. Dividing their total dimension by
$\phi^2$ gives $(\phi^4-1)/\phi^2=-1+2\phi$, whereas every
$\phi^{k-2}$ has nonnegative coefficients in the basis $1,\phi$.
This excludes $A_2\sqcup A_1$. In type $A_3$ the generated subcategory
already has all $24$ simples and is tensor equivalent to
$\mathcal H$ by \cite[Theorem~1.3(iv) and Corollary~1.7]{HL}.
\end{proof}

\section{Algebra structures in the exceptional category}\label{sec:objects}
\begin{proposition}\label{prop:exceptional-rank-two-algebra}
Let $\mathcal C$ be a complex fusion category with Grothendieck ring $R$ and
simple objects ordered as in \eqref{eq:dimensions}.
There is an indecomposable semisimple $\mathcal C$-module category of rank two
if and only if the object
\[
 B=1\oplus X_1\oplus X_2\oplus 2X_3\oplus 2X_4\oplus 3X_5\oplus 8X_6
\]
admits a connected separable algebra structure. Every such algebra has exactly
two isomorphism classes of simple right modules. If $\mathcal C$ is pseudo-unitary, this algebra structure exists if and only if $\mathcal C$ is Morita equivalent to $\mathcal H$.
\end{proposition}
\begin{proof}
Write $d_i=a_i+3h_i\phi$. Equation~\eqref{eq:dimensions} gives
\[
 a=(1,1,1,2,2,3,8)^{\mathsf t},\qquad h=(0,1,1,1,1,2,4)^{\mathsf t}.
\]
Suppose $\mathcal M$ has rank two. Its action matrices have the positive
module dimension vector as a common eigenvector, with eigenvalues $d_i$
\cite[Proposition~3.4.4]{EGNO}. Since $X_1$ is self-dual, its action matrix
is symmetric. Its eigenvalue $1+3\phi$ has minimal polynomial $t^2-5t-5$,
so its diagonal entries sum to five and its determinant is $-5$. The only
symmetric nonnegative integral matrix with these invariants, up to interchanging
the simples, is $\left(\begin{smallmatrix}1&3\\3&4\end{smallmatrix}\right)$.
The module dimensions are therefore proportional to $(1,\phi)$. Taking row $j$
of each action matrix to record the image of the $j$th module simple, comparison
of coefficients of $1,\phi$ in the eigenvector equation gives
\[
 \begin{pmatrix}a_i&3h_i\\3h_i&a_i+3h_i\end{pmatrix}
\]
for the action of $X_i$. The internal end of the smaller simple thus contains
$X_i$ with multiplicity $a_i$ and is isomorphic to $B$. It is connected
because the module object is simple. Its multiplication splits as a bimodule
map since its bimodule category is the semisimple Morita dual
\cite[Theorem~7.10.1 and Remark~7.12.5]{EGNO},
\cite[Theorem~2.16]{ENO}.

Conversely, give $B$ a connected separable algebra structure. Its right
modules form a semisimple category, and $B$ itself is simple since
$\operatorname{End}_B(B)\cong\operatorname{Hom}_{\mathcal C}(1,B)$.
For a simple right module $M$, let $w(M)_i$ be its multiplicity in
$X_i\otimes B$. By free-module adjunction this is also the multiplicity of
$X_i$ in the underlying object of $M$. In particular $w(B)=a$, and each
simple module occurs in some $X_i\otimes B$. The module category is therefore
indecomposable. Its free modules have Gram matrix
\[
 G_{ij}=\dim\operatorname{Hom}_B(X_i\otimes B,X_j\otimes B)
       =\sum_k a_k N_{jk}^{i}
       =a_i a_j+9h_i h_j,
\]
by the \certfile{candidate.json}{fusion matrices} in \cite[Appendix~A]{Rank7}. Decomposing the free modules gives $G=\sum_M w(M)w(M)^{\mathsf t}$. After removing the
column for $B$, the remaining sum is $9hh^{\mathsf t}$. Its rank is one,
so each remaining column is $t_Mh$. Since $h_1=1$, the $t_M$ are positive
integers satisfying $\sum_M t_M^2=9$, where the sum runs over $M\ne B$.

Write $U$ for the forgetful functor from right $B$-modules. We have
$\FPdim B=84+132\phi$ and $\sum_i h_i d_i=44+72\phi=(\phi/3)\FPdim B$.
Thus $\FPdim(UM)/\FPdim B=t_M\phi/3$. The internal end of $M$ has
Frobenius--Perron dimension $\FPdim(UM)^2/\FPdim B$
\cite[Exercises~7.16.8 and~7.16.9(ii)]{EGNO}. Consequently
\[
 \FPdim\bigl(\underline{\operatorname{End}}(M)\bigr)
   =(84+132\phi)\,\frac{t_M^2\phi^2}{9}
   =t_M^2\left(24+\frac{116}{3}\phi\right).
\]
This is an algebraic integer in $\mathbb Q(\sqrt5)$, whose ring of integers is
$\mathbb Z[\phi]$. It follows that $3\mid t_M$. The sum of squares is nine,
so there is exactly one simple right module besides $B$. The final assertion now follows from Theorem~\ref{thm:heckedual}.
\end{proof}

\begin{corollary}\label{cor:smallcentralmorita}
Let $\mathcal C$ be a pseudo-unitary categorification of the exceptional ring, and let $U$ be label $9$ in $\mathcal Z(\mathcal C)$ in the labeling of \cite[Appendix~B]{Rank7}. Then $\mathcal C$ is Morita equivalent to $\mathcal H$ if and only if $1\oplus U$ admits a connected \'etale algebra structure in $\mathcal Z(\mathcal C)$. The underlying object in $\mathcal C$ is $1\oplus X_6$.
\end{corollary}

\begin{proof}
Suppose first that $\mathcal C$ is Morita equivalent to $\mathcal H$. The parabolic subcategory on two adjacent generators has simple dimensions $1,\phi,\phi,\phi^2,\phi^2,\phi^3$. Its corresponding \'etale subalgebra of $I_{\mathcal H}(1)$ has dimension $D/(1+2\phi^2+2\phi^4+\phi^6)=9+12\phi$ by \cite[Theorem~4.10]{DMNO}.
This subalgebra contains the unit once and has trivial twist, properties preserved by the induced equivalence of centers. Among the nonunit twist-one labels, $U$ alone has the smallest dimension $8+12\phi$. Thus the transported algebra has underlying object $1\oplus U$. The restriction table in \cite[Theorem~8.1]{Rank7} gives $F(U)=X_6$ for the forgetful functor $F$. Applying the Verlinde formula to row $9$ of $S$ gives $[U^2:U]=2$.

Conversely, suppose $1\oplus U$ admits a connected \'etale algebra structure in $\mathcal Z(\mathcal C)$. Its underlying algebra $A=1\oplus X_6$ is connected. The central structure equips $\mathcal E=\mathcal C_A$ with its fusion category structure, and the free-module functor $F:\mathcal C\to\mathcal E$ is dominant \cite[Definition~3.17 and Remarks~3.18--3.19]{DMNO}. By \cite[Proposition~8.8]{ENO} its dimension is $D/\FPdim A=12+16\phi$. Write $L_j=F(X_j)$. Free-module adjunction gives the Gram matrix $(\langle L_i,L_j\rangle)_{ij}=I+N_6$, since $[X_6]$ is central and $N_6$ is symmetric \cite[Appendix~A]{Rank7}. In particular $L_0=1$. Each of $L_1,\ldots,L_4$ is a pair of distinct nonunit simples, and any two pairs meet in one simple. These four pairs share a simple $w$. Otherwise three pairs form a triangle, and no fourth pair can meet all three. Write $L_1=w+a,L_2=w+b,L_3=w+c,L_4=w+d$.

Let the coefficient of $w$ in $L_5$ be $h$. Its inner products with $L_1,\ldots,L_4$ give coefficient $2-h$ at all four leaves, and its squared norm is five. This gives either $L_5=w+a+b+c+d$ or $L_5=2w+e$, where $e$ is a new simple. Write $j$ for the coefficient of $w$ in $L_6$. The coefficients at $1,a,b,c,d$ are $1,4-j,4-j,5-j,5-j$. The norm bound $1+j^2+2(4-j)^2+2(5-j)^2\le20$ gives $j=3,4$. For $j=3$ the bound is an equality, and for $j=4$ there is one remaining coefficient of one. Using $\langle L_5,L_6\rangle=9$ leaves the two possibilities
\[
\begin{array}{c|l}
L_5 & L_6\\\hline
w+a+b+c+d&1+3w+a+b+2c+2d\\
2w+e&1+4w+c+d+e .
\end{array}
\]
These rows exhaust the simples of $\mathcal E$ by dominance. Put $y=\FPdim(a)=\FPdim(b)$. Then $c,d$ have dimension $1+y$, $w$ has dimension $1+3\phi-y$, and $e$, when present, has dimension $1+2y$. Equating the sum of squares to $12+16\phi$ gives respectively
\[
 5(y-\phi)\bigl(y-(\sqrt5-3)/10\bigr)=0,\qquad
 9\bigl(y-(\sqrt5-1)/6\bigr)^2=0 .
\]
Since $y\ge1$, the first row holds and $y=\phi$. Since $L_1,L_2$ are self-dual and $\FPdim w=\phi^3$, their respective summands $a,b$ of dimension $\phi$ are self-dual. Their squares are $1+a,1+b$, by the same reciprocity argument as in the rank-24 calculation. The category $\mathcal E$ is pseudo-unitary. Indeed, the dual of the dominant $F$ embeds the category of endofunctors of the regular $\mathcal E$-module into the dual of $\mathcal C$ with respect to $\mathcal E$ \cite[Theorem~7.17.4]{EGNO}, which is pseudo-unitary by \cite[Remark~2.19]{Ostrik}. Hence $a,b$ generate positive Fibonacci subcategories. If they commuted, they would generate $\mathrm{Fib}\boxtimes\mathrm{Fib}$ by \cite[Corollary~1.7]{HL}. The FP dimension quotient would have norm $16/5$, contrary to \cite[Proposition~8.15]{ENO}. Hence they generate the rank-six type-$A_2$ Fibonacci category by the same corollary. This is all of $\mathcal E$ since the first row gives exactly six simples.

Grossman's dual even category $\mathcal Q_2$ of the $2D2$ subfactor has precisely the same six dimensions \cite[\S4, before Lemma~4.4]{Grossman2D2}. For a simple $x$ of dimension $\phi$ in $\mathcal Q_2$, write $xx^*=1+y$.
Then $y$ is self-dual and simple since $xx^*$ is self-dual and
$\FPdim y=\phi^2-1=\phi<2$. Thus duality fixes one of the two
simples of dimension $\phi$, hence both.
The preceding argument now identifies $\mathcal Q_2$ with the positive type-$A_2$ category. It has an indecomposable module category of rank two \cite[\S4, following Corollary~4.20]{Grossman2D2}. Pulling its action back along the dominant $F$ gives an indecomposable rank-two $\mathcal C$-module category. Indeed, a decomposition preserved by the free modules would be preserved by every simple summand of every free module, hence by all of $\mathcal E$. Theorem~\ref{thm:heckedual} now gives the required Morita equivalence with $\mathcal H$.
\end{proof}

The test can also be stated entirely in the original fusion category. In this version, the object carries no prescribed half-braiding.

\begin{theorem}\label{thm:plain-small-algebra}
A pseudo-unitary categorification $\mathcal C$ of $R$ is Morita equivalent to $\mathcal H$ if and only if $1\oplus X_6$ admits a connected separable algebra structure in $\mathcal C$.
\end{theorem}
\begin{proof}
One implication follows by forgetting the central structure in Corollary~\ref{cor:smallcentralmorita}. For the converse give $A=1\oplus X_6$ a connected separable multiplication, and let $\mathcal M$ be its indecomposable category of right modules. Set $L_i=X_i\otimes A$, so $L_0=A$ is simple. Give each module $M$ the positive dimension $e_M=\FPdim(FM)/\FPdim A$, where $F$ forgets the action. Thus $e_{L_i}=d_i$, and
\[
 \sum_{M\in\Irr\mathcal M} e_M^2=\frac D{\FPdim A}=12+16\phi,
 \qquad \FPdim\underline{\operatorname{End}}_{\mathcal C}(M)
       =e_M^2\FPdim A
\]
by \cite[Exercises~7.16.8--7.16.9]{EGNO}. Free-module adjunction again gives $I+N_6$ for the Gram matrix of the $L_i$. The two decompositions and the two equations for $y$ in the proof of Corollary~\ref{cor:smallcentralmorita} therefore hold with these module dimensions. The first decomposition gives $y=\phi$ by positivity. In the second, $y=(\sqrt5-1)/6=(\phi-1)/3$. A simple of this dimension would have internal end of dimension $(9+12\phi)y^2=(2+\phi)/3$, which is not in $\mathbb Z[\phi]$. Only the first decomposition can occur, and $\mathcal M$ has rank six.

Let $\mathcal D$ be the Morita dual of $\mathcal C$ for $\mathcal M$. Apply the overlap calculation of Proposition~\ref{prop:heckemorita} in the common center. If $m$ is the multiplicity vector of $I_{\mathcal D}(1)$ on the seven twist-one labels, the equation $2+2a+c=6$ in the notation of that proof, together with $a\le2$ and $c\le3-a$, leaves $(a,c)=(2,0)$ or $(1,2)$. In the surviving free-module decomposition the six classes $L_0,\ldots,L_5$ span $K_0(\mathcal M)_\mathbb C$. Indeed, $L_1+L_2+L_3+L_4-L_5=3w$, giving every other simple by subtraction. Thus $[A]$ is a cyclic vector for the action of $K_0(\mathcal C)_\mathbb C$. By the bimodule isomorphism of \cite[Remark~2.19]{Ostrik}, the multiplicity of the one-dimensional irreducible corresponding to label $3$ in this module is $c$. A cyclic module for a semisimple algebra is a quotient of its regular module, so $c\le1$. This forces $(a,c)=(2,0)$. Thus $m=(1,1,2,0,0,1,1)$ and $\mathcal D$ has rank $m\cdot m=8$.

We compute the simple dimensions of $\mathcal D$ using its \certfile{rank_eight_dual.py}{central restriction matrix} as in Theorem~\ref{thm:heckedual}. Remove its unit column $m$, and write $H=S\operatorname{diag}(m_k/S_{0k})S^*-mm^{\mathsf t}$ for the residual row Gram matrix, extending $m$ by zero on all other labels. For $J=(11,9,15,19)$, substitution of the entries of $S$ gives
\[
 G=H_{J,J}=\begin{pmatrix}1&0&3&4\\0&4&6&3\\3&6&21&18\\4&3&18&25\end{pmatrix},
 \qquad V=H_{*,J}G^{-1},\qquad H=VGV^{\mathsf t}.
\]
A nonunit column with pivot entries $v=(r,s,t,u)^{\mathsf t}$ is $Vv$. Row $2$ gives $s\le t+u$. Applying the dimension and second-indicator formulas of Theorem~\ref{thm:heckedual} gives
\[
 d=(4r+s+u)+(r+t+2u)\phi,\qquad \nu_2=-2r-s+t .
\]
The rows of $V$ on dual central labels agree, so columns with indicator zero come in equal pairs.

Exactly one column has $r=1$, and its other entries are $s=0,t=3,u=4$ by the first row of $G$. It has dimension $8+12\phi$. The six other nonunit columns have $r=0$ and their triples $(s,t,u)$ have Gram matrix
\[
 \begin{pmatrix}4&6&3\\6&12&6\\3&6&9\end{pmatrix}.
\]
There are four $s=1$ triples, since a single $s=2$ would make $\sum su=3$ even. On the four triples $\sum t=6$ and $|t-1|\le1$, giving $t$-entries $(2,2,1,1)$ or $(2,2,2,0)$. In the latter case $\sum t^2=12$ uses all the $t$-weight, and $\sum tu=6$ puts all three units of $u$-weight on the three $s=1,t=2$ columns. This leaves $s=1,t=u=0$, contrary to $s\le t+u$.

In the former case both $s=0$ columns have $t=1$. The two $s=t=1$ columns have zero indicator, hence the same $u=b$. The two $s=1,t=2$ columns have $u$-sum $3-2b$. Using $\sum tu=6$, the $s=0$ columns have $u$-sum $2b$. For $b=1$ the sum of all six $u$-squares is at most $1+2+4=7$, whereas it must be nine. Thus $b=0$, and the $s=1,t=2$ columns have $u=0,3$. The eight dimensions are therefore
\[
 1,\ \phi,\ \phi,\ \phi^2,\ \phi^2,\ \phi^3,\ 4+8\phi,\ 8+12\phi .
\]

The two $\phi$-dimensional simples in $\mathcal D$ are Fibonacci generators, by the argument of Theorem~\ref{thm:heckedual}. If they commuted, the two-generator component calculation there would force the number of algebraic-unit dimensions to be divisible by four. There are six. Hence the pair generates the positive type-$A_2$ Fibonacci category by \cite[Corollary~1.7]{HL}, of dimension $12+16\phi$. Its corresponding \'etale subalgebra of $I_{\mathcal D}(1)$ has dimension $D/(12+16\phi)=9+12\phi$ by \cite[Theorem~4.10]{DMNO}. In $\mathcal Z(\mathcal C)$ its underlying object is $1\oplus U$ by the twist and dimension argument of Corollary~\ref{cor:smallcentralmorita}. That corollary proves the required Morita equivalence.
\end{proof}

\section{An algebra in the principal even category}\label{sec:witness}
Write $X=X_6$ in the principal even category $\mathcal C_*$ and
$A=\mathbf1\oplus X$. We give the two components of the multiplication on
$X\otimes X$ and verify associativity in the flat connection of \cite[\S7]{Rank7}.
All coefficients belong to $\mathbb Q(\phi,i,\sqrt3)$. The scalar component is
$\lambda p$, where $\lambda=3\phi$ and $p:X^2\to\mathbf1$ is normalized below.
The component $f:X^2\to X$ is given in Table~\ref{tab:algebra-witness}. On
summands containing the unit the multiplication is prescribed by the unit
isomorphisms.

\smallskip\noindent\emph{Path coordinates.}
Use the numerical vertex labels of the
\certfile{connection57.json}{flat connection}.
Write $o=0$ for the root and $e=1$ for the even vertex $x_1$ representing $X$.
The horizontal path $(0,14,2,15,1)$ picks out $X$ at depth four.
For each successive prefix, extend the previous summand by one edge,
transport the root projection onto the specified endpoint, and restrict to its
image as in \cite[\S7.3]{Rank7}. To fix bases in an idempotent image,
start with the idempotent $P$. At the first nonzero entry $P_{ab}$ in
row-major order take the image column $P_{*,b}$ and the coordinate row
$P_{a,*}/P_{ab}$, subtract their outer product and repeat on the
remainder. Intermediate vertices and neighborhoods are ordered by increasing
numerical label throughout. These are the conventions of the
\certfile{flat_transport.py}{flat transport calculation}.

Let $V(x,y)$ be the resulting fiber of $X$ and put
$V^2(x,y)=\bigoplus_j V(x,j)\otimes V(j,y)$, in that order, using the
ordinary lexicographic tensor basis in each block. At $o$ the only nonzero
fiber is $V(o,e)$, of dimension one. A morphism out of $X^2$ is determined
by its components with first vertex $o$. Indeed, as in \cite[\S7.2]{Rank7}, sliding a vertical
edge transports the root value to the neighboring vertex, so root evaluation
is injective. For target $\mathbf1$ the space of all root rows has dimension
one, and for target $X$ it has dimension nineteen. The fusion multiplicities
$[X^2:\mathbf1]=1$ and $[X^2:X]=19$ show that evaluation is onto these
two spaces. The root row $1$ at $(o,o)$ defines $p$, and the \certfile{algebra_coefficients.json}{nineteen entries} of Table~\ref{tab:algebra-witness} at $(o,e)$ define $f$. All
other root components vanish.

\begin{table}[htbp]
\centering\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{r|r|rrrr|rrrr}
$j$&$d$&$v_0$&$v_1$&$v_2$&$v_3$&$u_0$&$u_1$&$u_2$&$u_3$\\\hline
0&1&1&0&0&0&0&0&0&0\\
1&22&9&3&33&0&11&0&11&-11\\
2&22&-123&72&30&-24&-56&36&7&-10\\
3&31&-90&57&42&-39&-20&23&8&-3\\
4&62&36&3&-45&-27&47&-9&-6&15\\
5&145&933&-666&0&0&203&-116&0&0\\
6&1705&-363&396&-6846&4467&295&270&-3980&2975\\
7&155&-99&78&-273&156&-37&-26&-149&168\\
8&1&0&0&0&0&0&0&0&0\\
9&5258&-49887&29871&-7170&5736&-22666&14472&-3323&3479\\
10&655&-4293&2718&2142&-1413&-1791&1302&1200&-927\\
11&41&1536&-933&0&0&1630&-1013&0&0\\
12&37045&-367929&223173&66123&-58311&-187707&113949&38679&-23793\\
13&11&-81&45&0&0&-42&27&0&0\\
14&10&126&-72&63&-36&63&-36&24&-18\\
15&1705&-7971&4977&-1473&1401&-1723&1611&-719&413\\
16&4681&-17049&10962&6699&-4500&-4455&1194&3327&-4088\\
17&4495&-58023&35271&-8325&6165&-25989&15543&-4905&3195\\
18&10&126&-72&-63&36&63&-36&-24&18\\
\end{tabular}
\caption{The trivalent coefficient at each of the nineteen root paths. For
$h=(1,\phi,i,\phi i)$, row $j$ gives $f_j=(v\cdot h+\sqrt3\,u\cdot h)/d$.}
\label{tab:algebra-witness}
\end{table}

\smallskip\noindent\emph{Associativity.}
Parenthesized triple fibers are identified by concatenating paths. Since the
unit equations hold, only inputs $X^3$ require a check. Evaluate at $o$.
The output $\mathbf1$ has nineteen input coordinates, and the output $X$ has
$525$. For the latter, a coordinate is a path $o\to e\to j\to e$
through three $X$-fibers. The block at $j$ has size
$\dim V(e,j)\dim V(j,e)$. These sizes sum to
$1+4^2+4^2+5^2+5^2+9^2+19^2=525$.

For clarity we specify the complete arithmetic verification. Let $D_X$ be
the direct crossing of $X$, and $E_G=D_G^{-1}$ the inverse crossing for
$G=\mathbf1$ or $X$. Write $D_X(x,j;k,v)$ for its block with row
$V(x,j)$ and column $V(v,k)$, where $x,v$ and $j,k$ are vertically
adjacent. Given vertical edges $x\sim v$ and $y\sim z$, the
$(j,k)$ block of the crossing of $X^2$ is
\[
 D_{X^2}(x,y;z,v)_{j,k}
   =D_X(x,j;k,v)\otimes D_X(j,y;z,k)
   \qquad(j\sim k),
\]
and is zero when $j,k$ are not adjacent. For a morphism $g:X^2\to G$ the
transported component at $(v,z)$ is the diagonal block
\[
 g_{v,z}=\sum_{y\sim z} E_G(x,z)_{v,y}\;g_{x,y}\;D_{X^2}(x,y;z,v).
\]
This is the rectangular version of \cite[the flat transport equation in
\S7.2]{Rank7}. For the tensor unit $E_{\mathbf1}$ simply identifies the
same edge. Only the path $(0,21,2,22,1)$ is needed, because the first
horizontal factor $X$ at the root ends at $e$.

Write $f=b+\sqrt3\,a$ with rows $b,a$ over $K=\mathbb Q(\phi,i)$, and
denote their respective transports at $(e,e)$ by $B,H$. Each is a
$19\times525$ matrix. Write $P=p_{e,e}$. Let $J$ insert a row of length
$19^2$ into the block $j=e$ of a row of length $525$, and let $u$ be
the coordinate row supported with value one on the sole path through
$j=o$. For root rows $v,w$ and the transported matrix $W$ of $w$, put
\[
 L(v,w;W)=J(w\otimes v)-vW.
\]
The two terms multiply the first and the last pair of factors, respectively.
In the unit-output channel the common nonzero factor $\lambda$ cancels.
In the $X$-output channel the scalar product on the first or last pair
contributes $\lambda(u-P)$. The table records the residuals after substitution.
\[
\begin{array}{c|c|c}
\text{output}&\text{residual over }K&\text{number of nonzero entries}\\\hline
\mathbf1 & b-b_{e,o},\quad a-a_{e,o} & 0,\ 0\quad(19\text{ entries each})\\
X & L(b,b;B)+3L(a,a;H)+3\phi(u-P) &0\quad(525\text{ entries})\\
X & L(a,b;B)+L(b,a;H) &0\quad(525\text{ entries})
\end{array}
\]
The \certfile{algebra_witness.py}{supplied verifier} forms each displayed tensor block and product from
the connection and Table~\ref{tab:algebra-witness}. It uses \certfile{phi_matrix.py}{rational coordinates} in the basis $(1,\phi,i,\phi i)$ with $\phi^2=\phi+1$
and $i^2=-1$. These equations are precisely the coefficients of $1$ and
$\sqrt3$ in the two associativity channels. Root injectivity therefore proves
associativity in $\mathcal C_*$.

Finally $A$ is haploid, since $X$ is a nonunit simple. Composing the
multiplication with the projection $A\to\mathbf1$ gives the direct sum
of the unit pairing and the nonzero pairing $3\phi p$ on the self-dual
simple $X$. It is nondegenerate. Since $\mathcal C_*$ is unitary, this nondegenerate pairing makes $A$
a rigid haploid algebra in the sense of \cite[Definition~2.14]{CGGH}.
It is therefore isomorphic to a Q-system by \cite[Theorem~3.2]{CGGH}. In particular it is separable. Theorem~\ref{thm:plain-small-algebra}
now proves the Morita equivalence in Theorem~\ref{thm:main}.

\section{The possible Hecke actions and the parabolic modules}\label{sec:based-actions}
We retain the three generator labels when comparing actions on simple objects.

\begin{theorem}\label{thm:based-list}
Let $n$ be the rank of an indecomposable $\mathcal H$-module category. Its three action matrices occur in the following exhaustive list of integral matrix triples. The column $q$ counts four-vertex components for the two endpoint generators. The last column gives the internal end at a simple of minimum module dimension, up to exchanging the endpoint labels. Multiplication need still be specified on each displayed object.
\[
\begin{array}{rcrrl}
\toprule
 n & (a,c)&\#\text{ triples} & q &\text{minimum internal end} \\\midrule
 2 &(2,1)&1&0&A\text{ of Proposition~\ref{prop:heckemorita}}\\
 4 &(1,2)&1&0&B_4\\
 6 &(0,3)&1&0&1+[13]+[2132]+[121321]\\
 8 &(2,0)&2&2&1+[12]+[21]+[121]\\
 10&(1,1)&1&2&1+[2132]+[12321]\\
 12&(0,2)&1&2&1+[13]\\
 16&(1,0)&2&4&1+[121]\\
 18&(0,1)&0&-&\text{---}\\
 24&(0,0)&1&6&1\\\bottomrule
\end{array}
\]
The two triples at each of ranks eight and sixteen are exchanged by the endpoint symmetry. To specify $B_4$, choose the lexicographically first reduced expression for each permutation. Its summands, grouped by Coxeter length, are given by
\[
\begin{aligned}
 B_4={}&1+[13]+[121]+[123]+[232]+[321]\\
 &+[1213]+[1232]+[1321]+2[2132]+[2321]\\
 &+[12132]+[12321]+[21321]+3[121321].
\end{aligned}
\]
\end{theorem}

\begin{proof}
Proposition~\ref{prop:heckemorita} gives $n=2+2(2-a)+6(3-a-c)$ with $0\le a\le2$ and $0\le c\le3-a$. These nine values are distinct. Write $N_i$ for the action of $Y_i$. As in the proof of Theorem~\ref{thm:heckedual}, the symmetric matrix $N_i$ is a perfect matching with a loop at exactly one endpoint of every edge. If an edge is oriented from the unlooped to the looped vertex, the module dimension increases by a factor of $\phi$. The full three-colored graph is connected. The exponents of the module dimensions relative to the smallest therefore define integer heights, increasing by one on each oriented edge.

For two colors with braid relation of length $m$, each alternating cycle has at most $2m$ vertices, by the distance argument in the proof of Theorem~\ref{thm:heckedual}. The following gives a small enumeration of all triples and specifies the accompanying exact computation in \certfile{hecke_actions.py}{\texttt{certificates/hecke\_actions.py}}.

First fix the endpoint colors $1,3$. Each component is a double edge or a commuting square. A square has levels $(0,1,1,2)$ relative to its minimum. Up to color-preserving isomorphism its orientation is unique, as is that of a double edge. For every $0\le q\le\lfloor n/4\rfloor$, start with $q$ such squares and $(n-4q)/2$ double edges. The partial matching of color $2$ is initially empty.

Partition the color-$1$ edges into sets of one, two or three edges, each set being a proposed component for colors $1,2$. For a set of size $k$, label the two vertices of each edge by its lower and upper endpoint. Enumerate the perfect matchings on these $2k$ vertices and the $2^k$ choices of their orientations. Keep exactly the connected patterns with consistent heights and with $N_1N_2N_1=N_2N_1N_2$. For a fixed ordered collection of labeled edges there are respectively $1,1,6$ patterns at $k=1,2,3$. Insert such a pattern for each part of the partition. Reject inconsistent heights, any $2,3$-component larger than six, and every completed $2,3$-component on which the braid relation fails. At completion require the three-color graph to be connected. Each test follows from a necessary relation. Conversely the remaining triples satisfy the Fibonacci quadratics, endpoint commutation and both braid relations, hence act by the specialized Hecke ring. Products along reduced words have nonnegative entries.

To compare the resulting graphs, start at each possible root, number newly discovered vertices in breadth-first order using colors $1,2,3$ in that order, and record at each vertex the signed neighbor number for each color. Use the smallest record from all roots. Equality of records is exactly color- and orientation-preserving isomorphism. Running the enumeration gives the counts and values of $q$ in the table. Interchanging the first and third colors interchanges the two records wherever there are two. Finally, for any minimum vertex $m$ and any reduced word $w=i_1\cdots i_k$, the multiplicity of $[w]$ in its internal end is the diagonal entry $(N_{i_1}\cdots N_{i_k})_{mm}$. Evaluating these $24$ entries gives the last column. When there is more than one minimum, the entries agree at all minima of the same triple.
\end{proof}

\begin{proposition}\label{prop:parabolic-modules}
At module ranks $24,16,12,8$ every triple in Theorem~\ref{thm:based-list} admits precisely one module category up to $\mathcal H$-module equivalence. Up to the endpoint exchange, representatives are the regular category and the following inductions:
\[
\begin{array}{rclr}
\toprule
\text{module rank}&\text{parabolic}&\text{parabolic module}&\text{dual rank}\\\midrule
16&\langle Y_1,Y_2\rangle&\text{odd part of the }2D2\text{ subfactor}&12\\
12&\langle Y_1,Y_3\rangle&\text{regular Fibonacci bimodule}&12\\
8&\langle Y_1,Y_2\rangle&\text{rank-two }\mathcal{TT}_3\text{ module}&8\\\bottomrule
\end{array}
\]
\end{proposition}

\begin{proof}
For a full standard parabolic $\mathcal P$, choose the shortest representatives $r$ for the cosets $rW_{\mathcal P}$ in $S_4$. Tensoring by $Y_r$ identifies the regular right $\mathcal P$-module with the full component on the simples $Y_{rw}$, $w\in W_{\mathcal P}$. Indeed $\ell(rw)=\ell(r)+\ell(w)$, so this module functor gives a bijection on simples. Thus $\mathcal H$ as a right $\mathcal P$-module is a sum of $[S_4:W_{\mathcal P}]$ copies of $\mathcal P$. For a connected separable algebra $B$ in $\mathcal P$, the induced module $\mathcal H_B\simeq\mathcal H\boxtimes_{\mathcal P}\mathcal P_B$ has rank $[S_4:W_{\mathcal P}]\operatorname{rank}(\mathcal P_B)$ and is indecomposable.

Conversely, choose a minimum simple of a module category of any of the four ranks in question, with internal end $B$. At rank $24$ the unit internal end gives the regular module. At the other ranks all summands of $B$ lie in the indicated parabolic, or its image under the endpoint exchange. Fullness places its multiplication, unit, and bimodule splitting in that parabolic. Its module category is therefore induced. In type $A_2$ the two parabolics are copies of $\mathcal{TT}_3$. Grossman's classification gives exactly one indecomposable module at each of ranks two, four, and six, with the rank-four module coming from $2D2$ \cite[Theorems~4.18 and~4.19, Corollary~4.20]{Grossman2D2}. The unitary classification applies to complex separable algebras by \cite[Corollary~3.8]{CGGH}. The index of the parabolic is four, giving module ranks eight and sixteen. Inducing along the other adjacent pair gives the endpoint exchange. Its triple is different: the minimum internal ends have different support.

For the endpoint parabolic $\mathcal P\simeq\mathrm{Fib}\boxtimes\mathrm{Fib}$ the index is six. In a rank-two $\mathcal P$-module each factor acts by the Fibonacci matching. Restricted to the first factor the smaller simple has unit internal end, so this restriction is the regular module. The second commuting action is a tensor functor from $\mathrm{Fib}$ to the endofunctors of the regular module compatible with the first action. The latter identify with right multiplication by $\mathrm{Fib}^{\mathrm{rev}}$. The nontrivial generator goes to the unique simple of dimension $\phi$, so this functor is a tensor equivalence. Such an equivalence exists by the Fibonacci braiding and is unique up to tensor isomorphism since $\operatorname{Aut}_{\otimes}(\mathrm{Fib})=1$ \cite[Lemma~8.3]{HL}. This is precisely the regular Fibonacci bimodule after identifying the opposite factor. The last column follows from $v\cdot v$ in Proposition~\ref{prop:heckemorita}.
\end{proof}

\subsection{The Brauer--Picard action}
\begin{theorem}\label{thm:brpic}
The Brauer--Picard group of $\mathcal H$ is cyclic of order two. Its generator is the bimodule of the endpoint exchange $\sigma$. Two indecomposable $\mathcal H$-module categories have tensor equivalent duals precisely when they are in the same $\langle\sigma\rangle$-orbit.
\end{theorem}
\begin{proof}
For an invertible self-bimodule the dual has rank $24$. The fixed-vector calculation of Proposition~\ref{prop:heckemorita} gives $v=h$ and left module rank $h\cdot h=24$. Proposition~\ref{prop:parabolic-modules} identifies this left module with the regular one. Hence every invertible bimodule is obtained from a tensor autoequivalence, unique modulo conjugation by invertible objects. The unit is the only invertible object of $\mathcal H$. The three simples of dimension $\phi$ must be permuted preserving their commutation relations. The endpoint exchange exists by diagram symmetry. An autoequivalence fixing all three can be marked on their Fibonacci subcategories by \cite[Lemma~8.3]{HL}, and then is tensor isomorphic to the identity by \cite[Lemma~5.3]{Tang}. Finally a tensor equivalence between two duals, composed with their defining Morita bimodules on either side, gives an invertible self-bimodule carrying one module category to the other. Twisting by such a self-bimodule conversely preserves the dual up to tensor equivalence.
\end{proof}

\section{The two exceptional modules and their duals}
\subsection{The two rank-two module categories}\label{sec:mixed-two}
\begin{theorem}\label{thm:exact-two}
Up to $\mathcal H$-module equivalence, the two modules of
Corollary~\ref{cor:twoheckemodules} exhaust the indecomposable
$\mathcal H$-module categories of rank two. Their duals are the principal
and dual even categories of the index-$\phi^4$ subfactor.
\end{theorem}
\begin{proof}
Fix the rank-two module $\mathcal M$ with dual $\mathcal C_*$, and
let $\mathcal N$ be another rank-two module. Put
$\mathcal K=\operatorname{Fun}_{\mathcal H}(\mathcal M,\mathcal N)$.
This is an indecomposable module over the dual of $\mathcal M$, and
Morita transport bijects its module equivalence class with that of
$\mathcal N$. Both rank-two modules have the same central multiplicity
vector $v=(1,1,2,1,0,0,0)$ by Proposition~\ref{prop:heckemorita}.
The multifusion version of Ostrik's formula
\cite[Remark~2.19]{Ostrik} gives $\operatorname{rank}\mathcal K=7$.
More precisely, the simple matrix block indexed by $i$ has corner
sizes $v_i$ and $v_i$. Its off-diagonal rectangular block, viewed over
the first corner, is the sum of $v_i$ copies of its $v_i$-dimensional
simple representation. Thus $K_0(\mathcal K)_{\mathbb C}$ affords
the regular character of $K_0(\mathcal C_*)_{\mathbb C}$.

Order the two simples of each $\mathcal H$-module by increasing
dimension. A simple functor $F\in\mathcal K$ has an integral
multiplicity matrix commuting with $P$ of
Proposition~\ref{prop:heckemorita}. It is therefore $a_F I+b_F P$
with $a_F,b_F\ge0$, and we set $d_F=a_F+b_F\phi$. Its adjoint
has the transpose matrix, which here is the same matrix. Thus
$F^*G$ has dimension $d_Fd_G$ in $\mathcal C_*$, since its spectral
radius on $\mathcal M$ is its Frobenius--Perron dimension.
This product contains the unit exactly $\delta_{FG}$ times, by adjunction.

Write $m_0,n_0,n_1$ for the smaller simple of $\mathcal M$ and
the two ordered simples of $\mathcal N$. In the Morita bicategory,
the two composites from $\mathcal M$ through the regular module to
$\mathcal N$ corresponding to $m_0,n_j$ have $F$-multiplicities
$[F(m_0):n_j]$ by rigidity. Their Gram matrix depends only on the
based actions of $\mathcal H$ on the two modules. Indeed its $(j,k)$
entry is the inner product in $\mathcal H$ of the internal end
$[m_0,m_0]$ and the internal Hom $[n_j,n_k]$, by two applications
of adjunction (dualing the off-diagonal internal Hom has no effect
on this pairing). Those internal Hom multiplicities come directly
from the matrices $P^{\ell(w)}$. We may therefore compute the Gram
matrix with $\mathcal N=\mathcal M$. In that case $F$ runs through
the seven exceptional simples, and the coefficients of $d_F$ in
\eqref{eq:dimensions} give
\[
 \sum_F
 \begin{pmatrix}a_F^2&a_Fb_F\\a_Fb_F&b_F^2\end{pmatrix}
 =\begin{pmatrix}84&132\\132&216\end{pmatrix}.
\]

Here are details of the small integral enumeration. For each of seven
unordered nonzero pairs take $0\le a\le9$, $0\le b\le14$ and impose
the three Gram equations. Require $d_Fd_G-\delta_{FG}$ to lie in
the additive monoid generated by
$1+3\phi,2+3\phi,3+6\phi,8+12\phi$. There are twelve multisets.
For each multiset, in decreasing lexicographic order, enumerate a
symmetric matrix $A$ for $X_1$ by listing, independently for every
row $i$, the expressions of $(1+3\phi)d_i$ as
$\sum_j A_{ij}d_j$, with $A_{ij}\in\{0,\ldots,5\}$. The bound follows
from symmetry and the spectral radius $1+3\phi<6$. Retain
$\operatorname{tr} A=7$ and $\sum A_{ij}^2=41$, the regular traces
of $X_1$ and $X_1^2$. Do the same for $X_2$, with matrix $B$.
Their squares force $K=A^2-A-I=B^2-B-I$ as the matrix for $X_6$.
The remaining matrices for $X_3,X_4,X_5$ are respectively
$BA-K$, $AB-K$, $B(AB-K)-K$. Test nonnegativity, regular traces
and all products against the \certfile{candidate.json}{exceptional fusion table}. With column
vectors this uses left matrix multiplication, or equivalently
the dual action if the module is written on the right.
The accompanying certificate \certfile{mixed_rank_two.py}{\texttt{mixed\_rank\_two.py}} implements
these loops. It gives four labelings of each of the following profiles
and no others:
\[
\begin{array}{c|l}
 & (a_F,b_F)\text{ with repeated entries}\\ \hline
\mathrm{I}&(1,0),(1,3)^2,(2,3)^2,(3,6),(8,12)\\
\mathrm{II}&(1,1)^2,(3,6),(4,4),(4,7)^2,(5,8).
\end{array}
\]
Superscripts here indicate multiplicities. In profile I the simple
of dimension one is a module equivalence: its composites with its
adjoint in both orders contain the unit, of the same dimension.
In profile II the two minimum simples have internal ends
$1\oplus X_1$ and $1\oplus X_2$, one of each, as the two corresponding
diagonals of each surviving action show.

There is at most one internal-end algebra up to isomorphism on
$1\oplus X_1$. To see this, put $X=X_1$. The spaces from $X^2$
to $1$ and $X$ are both one-dimensional. Fix bases $p,q$ in them.
With the unit normalized, a multiplication is specified by
$\lambda p$ and $\mu q$. The unit-channel pairing of an internal end
of a simple is nondegenerate by rigidity, so $\lambda\ne0$.
In the $X$-output channel on $X^3$, associativity gives
\[
 \lambda(p\otimes 1-1\otimes p)
  +\mu^2\big(q(q\otimes1)-q(1\otimes q)\big)=0
\]
in strict notation. The first difference is nonzero: the two adjacent
unit-channel projections for $X$ satisfy $e_1e_2e_1=d_X^{-2}e_1$,
and $d_X>1$. Hence $\mu\ne0$ and $\lambda/\mu^2$ is uniquely
determined. Rescaling the $X$ summand identifies all multiplications
with that ratio. Every module in profile II is reconstructed from the
same algebra $1\oplus X_1$. Both profiles occur by
Corollary~\ref{cor:twoheckemodules}.
\end{proof}

\subsection{The endpoint exchange on the two rank-two modules}\label{sec:rank-two-flip}
\begin{theorem}\label{thm:even-equivalence}
The endpoint exchange of $A_3$ interchanges the two rank-two
$\mathcal H$-module categories. Their Morita duals, the two even
categories of the index-$\phi^4$ subfactor, are tensor equivalent.
In particular there is exactly one tensor equivalence class of duals
arising from these two modules.
\end{theorem}
\begin{proof}
Write $\sigma$ for the endpoint exchange and
$\mathcal E=\mathcal H\rtimes\langle\sigma\rangle$ for the crossed
product with the diagram action of \cite[Proposition~5.4]{Tang}.
Suppose the class of a rank-two $\mathcal H$-module $\mathcal M$ were
fixed. Its group of module autoequivalences is trivial since its dual has
exceptional fusion ring and no nonunit invertible object. Choose a
$\sigma$-twisted module equivalence $U$ of $\mathcal M$ with itself.
Its square is module isomorphic to the identity. After choosing this
isomorphism, the associativity defect of the action is an ordinary
normalized scalar $3$-cocycle on $C_2$: natural automorphisms of the
identity module functor are scalars since the module is indecomposable.
Explicitly, two compositions of the chosen products $U_gU_h\to U_{gh}$
differ by a scalar; fourfold composition gives the cocycle identity.
Changing these products by scalars changes the cocycle by a coboundary.
Hence $\mathcal M$ extends to a rank-two module over $\mathcal E$ or
over its associator twist $\mathcal E^\omega$, where
$\omega(g,h,k)=(-1)^{ghk}$ for $g,h,k\in\mathbb Z/2$.
Here the homogeneous degree-one factor acts by $U$ and the degree-zero
action is the prescribed $\mathcal H$-action. We show both ranks are impossible.

Use the $74$-label CHEVIE ordering of the modular data of
$\mathcal Z(\mathcal E)$ in \cite[Convention~1.1, Proposition~8.3 and Appendix~A]{Tang}; in particular the indexing in this paragraph starts at one.
The tensor unit is label $9$ (the positive row), and the central sign
of the grading is label $29$ (the other dimension-one label).
Put $h=[I_{\mathcal E}(1)]$. Its nonzero multiplicities are
\[
\begin{array}{c|c}
\text{labels}&h_i\\ \hline
9,10,29,30&1\\
15,33&2\\
4,5,13,14&3.
\end{array}
\]
For verification, the endpoint exchange on the complex Hecke algebra is
inner: the standard element for the longest word is invertible and
intertwines each generator with the opposite marked generator, by the
length rule. Each of the five irreducibles therefore extends to the
crossed product in two ways (rescale the intertwiner so its square is
one). Each extended character has the old degree and twice the old formal
codegree. Indeed the coefficient-of-unit trace vanishes on the odd
component, and the two extended characters there cancel. The
character expansion of this trace divides the coefficients on the
even component by two. By \cite[Theorem~2.13]{Ostrik}, the new vacuum
entry of each such central label is half the old vacuum entry, and its
multiplicity is the degree. In the order $0,1,4,9,10$ for the old
labels, the five new vacuum entries multiplied by $120$ are
$9-4\sqrt5,9+4\sqrt5,3,6-2\sqrt5,6+2\sqrt5$. Each occurs exactly twice
on the new twist-one columns, giving the table.

Let $J$ be the set of twist-one columns of the $74$-label datum and
$R_i$ the rational coefficient of row $i$ of $60(S-I)$ on $J$, in
the basis $1,\sqrt5$. With $e_i$ denoting coordinate rows restricted
to $J$, the entries of the CHEVIE matrix \texttt{HS4} give
\[
 (h-4e_9)|_J=
 \frac{R_9-R_{10}}{30}-\frac{R_{45}+R_{47}}{20}
 +4(e_4+e_5)+2(e_{13}+e_{14}+e_{15}+e_{33}).
\]
The certificate \certfile{h4_rank_bound.py}{\texttt{h4\_rank\_bound.py}} verifies this identity
on all $21$ columns from the \certfile{h4_rank_bound.json}{accompanying integer entries}.
If $v$ is the induced-unit vector of a Morita dual then $v$ is integral,
$Sv=Tv=v$, and $v_9=1$. Rational and irrational parts vanish separately
in $(S-I)v=0$. The displayed identity gives
$\operatorname{rank}\mathcal M=h\cdot v\ge4$.

It remains to check the associator twist. Every central simple has a
homogeneous underlying object since the grading group is abelian and
its grading projections commute with every half-braiding. For a
homogeneous central object of degree $g$ replace its half-braiding on
degree $k$ by $i^{gk}$ times the old half-braiding. This gives a
bijection on central simples in the cocycle-twisted category: the
half-braiding hexagon picks up $(-1)^{gk\ell}$, exactly the coboundary
in $k,\ell$ of $i^{gk}$. The inverse uses the reciprocal scalar.
The monodromy between degrees $g,k$ acquires $(-1)^{gk}$.
Positive trace on underlying endomorphisms is unchanged, since simple
dimensions and decompositions of underlying objects agree. The twist
in odd degree now differs by a factor $i$, by the positive spherical
spin-statistics formula (trace of self-braiding divided by dimension).
The odd labels are those with $S_{29,j}=-S_{9,j}$; none of them has
old twist $i$ or $-i$, by the CHEVIE twist entries checked in the \certfile{h4_rank_bound.py}{same certificate}. Thus all new twist-one labels lie on old even twist-one
columns, where $S$ and $T$ are unchanged. The ten labels in the table
are even, and the same formal codegree argument applies because the
crossed fusion ring is unchanged. The four-row identity again gives
module rank at least four. This excludes a fixed point; the assertion
now follows from Theorem~\ref{thm:exact-two} and twisting the module
action by the endpoint tensor autoequivalence.
\end{proof}

\section{The two rank-four modules}\label{sec:rank-four}

\begin{proposition}\label{prop:x5-algebra}
In the principal exceptional even category $\mathcal C_*$, the object
$\mathbf1\oplus X_5$ admits exactly one connected separable algebra
structure up to isomorphism.
\end{proposition}
\begin{proof}
Put $X=X_5$. The components of a unital multiplication on $X^2$ are a
scalar multiple $\lambda p$ of a cap and a trivalent map $f$, with
$\dim\operatorname{Hom}(X^2,X)=2$. We use the conventions of
Section~\ref{sec:witness}. Vertex $4$ represents $X$ on the principal
shading of the connection. In fact the horizontal path
$(0,14,2,15,1,18,4)$ produces a simple whose root endpoint is $4$,
and its root fusion matrix is that of $X_5$ in
\cite[\S7]{Rank7}. Let $f_0,f_1$ be the trivalents with root rows
$(1,0),(0,1)$ and normalize the cap to have root row $1$. Write
$f=u f_0+v f_1$. On $X^3$ the unit-output associativity equations are
identically zero, and the $X$-output equations have the form
\[
 C(\lambda,u^2,uv,v^2)^{\mathsf t}=0,\qquad C\in
 \mathrm{Mat}_{25\times4}(\mathbb Q(\phi,i)).
\]
For reproducibility, transport the two basis rows and the cap along
$(0,21,2,22,1,25,4)$ by the rectangular transport formula of
Section~\ref{sec:witness}. Denote the transported trivalents at
$(4,4)$ by $T_0,T_1$ and the cap by $P'$. With $J$ inserting the
block through vertex $4$, put
$K_{ij}=J(f_j\otimes f_i)-f_iT_j$, using root rows in this formula.
The columns of $C$, written as rows, are the coordinate through vertex
$0$ minus $P'$, followed by $K_{00}$, $K_{01}+K_{10}$, and $K_{11}$.
The two unit-output rows are $f_i$ minus their transports at $(4,0)$.
The number of coordinates is $\sum_t [X^2:X_t]^2=1+1+1+1+1+4+16$.

In these coordinates a generator of the nullspace uses the two scalars
\[
\begin{aligned}
15476450\,u_0={}&-15859892-66430836\phi
                   +(179424609+145181572\phi)i,\\
9580820184100\,\lambda_0={}&-1017230700760651-1673974894904853\phi\\
 &{}-(1199101828642268+1935006977262554\phi)i .
\end{aligned}
\]
Exact row elimination gives pivots in columns $1,2,3$ (numbered from
one), and multiplication by $(\lambda_0,u_0^2,u_0,1)^{\mathsf t}$
gives zero on all $25$ coordinates. The file \certfile{algebra_x5.py}{\texttt{algebra\_x5.py}}
performs the transport, the elimination and the substitution from the
original connection. Hence $v=1$, $u=u_0$, $\lambda=\lambda_0$ gives
an associative multiplication. Its unit pairing is nondegenerate
because $\lambda_0\ne0$, so it is separable by
\cite[Theorem~3.2]{CGGH}. Every nonzero solution of the coefficient
equations has $v\ne0$ and then $u=vu_0$, $\lambda=v^2\lambda_0$.
Rescaling the simple summand $X$ identifies all these structures.
If $u=v=\lambda=0$ then $X$ is a square-zero ideal, precluding
separability: the unit quotient $\mathbf1$ is a right module and the
surjection $\mathbf1\oplus X\to\mathbf1$ has no right-module section.
\end{proof}

\begin{proposition}\label{prop:x5-rank-four}
For any connected separable multiplication on $1\oplus X_5$ in either exceptional even category, its six-simple module category corresponds under the rank-two Morita equivalence to an $\mathcal H$-module category of rank four.
\end{proposition}
\begin{proof}
Put $B=1\oplus X_5$ and $F_i=X_i\otimes B$. Their Gram matrix is the matrix for right multiplication by $1+X_5$, by free-module adjunction. Successively splitting off the known constituents gives
\[
 F_0=a,\quad F_1=b,\quad F_2=c,\quad F_3=b+d,\quad
 F_4=c+d,\quad F_5=a+b+c,\quad F_6=2b+2c+e+f.
\]
Indeed the first three rows are orthonormal, and the norms and pairings of the next two rows leave the same new simple $d$. The final row has no $d$ summand and its residual squared norm after removing $2b+2c$ is two. Thus $a,b,c,d,e,f$ are six pairwise distinct simples and exhaust the module category. In the normalization $d_a=1$ one has $d_d=1$, $d_b=d_c=1+3\phi$ and $d_e+d_f=4$. The dimension formula $\sum d_i^2=D/\FPdim B=D/(4+6\phi)$ gives $d_e^2+d_f^2=8$, hence $d_e=d_f=2$.

Let $\mathcal M_2$ realize the chosen even category and let $\mathcal N$ be the transported Hecke module.
The six simples above correspond to module functors $F:\mathcal M_2\to\mathcal N$.
Taking adjoints preserves their dimension ratios. Indeed, for positive module dimension
vectors $u,v$ of $\mathcal M_2,\mathcal N$ and multiplicity matrices $A_F$,
the numbers $v^{\mathsf t}A_Fu$ form a positive dimension vector for both
composition actions, and $u^{\mathsf t}A_{F^*}v=v^{\mathsf t}A_Fu$ since
$A_{F^*}=A_F^{\mathsf t}$.

The equation $\operatorname{rank}\operatorname{Fun}_{\mathcal H}(\mathcal N,\mathcal M_2)=2+2a+c=6$ leaves Hecke rank four or eight. In the latter case, Proposition~\ref{prop:parabolic-modules} gives $\mathcal N\simeq\mathcal H\boxtimes_{\mathcal P}\mathcal U$, where $\mathcal P\simeq\mathcal{TT}_3$ and $\mathcal U$ is its unique rank-two module. The restriction of $\mathcal M_2$ to $\mathcal P$ is indecomposable by its Fibonacci matching, so it is also equivalent to $\mathcal U$. Induction--restriction adjunction identifies this functor category with $\operatorname{Fun}_{\mathcal P}(\mathcal U,\mathcal U)$. Under precomposition with the induced $\mathcal P$-module endofunctors it is the regular module for the parabolic dual, which is again $\mathcal{TT}_3$ \cite[\S4, following Corollary~4.20]{Grossman2D2}. Induction of these endofunctors gives a unital tensor functor to the Hecke module dual, so their Frobenius--Perron dimensions are preserved. The positive dimension vector is therefore proportional to $(1,\phi,\phi,\phi^2,\phi^2,\phi^3)$. Its ratios are powers of $\phi$, whereas the computed vector contains both $1$ and $2$. This forces Hecke rank four.
\end{proof}

\begin{theorem}\label{thm:rank-four-count}
There are precisely two indecomposable rank-four $\mathcal H$-module
categories up to module equivalence. The endpoint exchange interchanges
them. Their duals form one tensor equivalence class of rank eight.
\end{theorem}
\begin{proof}
Let $\mathcal M_+,\mathcal M_-$ be the two rank-two modules, and let
$\mathcal N$ have rank four. For either choice $\mathcal M$ of the
rank-two module, the category $\mathcal K=\operatorname{Fun}_{\mathcal
H}(\mathcal M,\mathcal N)$ has six simples by the overlap formula,
since the central vectors of the two modules are $(1,1,2,1,0,0,0)$
and $(1,1,1,2,1,0,0)$. Order the rank-four vertices as two
lower--upper pairs for the endpoint color. Both endpoint matrices
are $\operatorname{diag}(P,P)$, while the middle color joins the first
lower vertex to the second upper vertex and the second lower vertex
to the first upper vertex, with a loop at each upper vertex.
Intertwining all three colors forces the matrix of any $F\in\Irr
\mathcal K$ to be a column of two identical blocks $a_F I+b_F P$.
Indeed each endpoint block commutes with $P$ and the middle matching
identifies its first and second copies. Set $s_F=a_F+b_F\phi$.

Read the multiplicities of the images of the lower rank-two vertex
at the first lower and upper rank-four vertices. Applying the
internal-Hom Gram identity from Theorem~\ref{thm:exact-two} gives
\[
 \sum_F\begin{pmatrix}a_F^2&a_Fb_F\\a_Fb_F&b_F^2\end{pmatrix}
 =\begin{pmatrix}42&66\\66&108\end{pmatrix}.
\]
Explicitly, the right side is the leading $2\times2$ principal submatrix of
$\sum_{w\in S_4}(P^{\ell(w)})_{00}N_{w}$, with $N_w$ the product
of the rank-four action matrices along any reduced word for $w$.
The matrix of $F^*G$ on the two vertices is
$2(a_FI+b_FP)(a_GI+b_GP)$. Thus its dimension in the exceptional
even category is $2s_Fs_G$, and its unit multiplicity is $\delta_{FG}$.
It follows that $2s_Fs_G-\delta_{FG}$ lies in the additive monoid
generated by $1+3\phi,2+3\phi,3+6\phi,8+12\phi$.

Exactly fifteen multisets of six nonzero pairs of nonnegative integers
satisfy the Gram identity. To reproduce the enumeration, take pairs
in lexicographic order with repetition, $0\le a\le6$, $0\le b\le10$.
After subtracting each outer product, discard a residual matrix with a
negative entry or determinant. Keep the zero residual after the sixth
pair. The monoid test above leaves two multisets of $s_F$:
\[
\begin{array}{c|ccc}
 &\multicolumn{3}{c}{\text{entries, each repeated twice}}\\
\mathrm{I}&1+\phi&2+2\phi&4+7\phi\\
\mathrm{II}&1+3\phi&2+3\phi&4+6\phi .
\end{array}
\]
The certificate \certfile{rank_four_profiles.py}{\texttt{rank\_four\_profiles.py}} implements these tests
by nonnegative integer arithmetic.

The basic subfactor bimodule supplies a functor between $\mathcal M_+$
and $\mathcal M_-$ with matrix $I+P$, since it has dimension
$\phi^2$ and commutes with $P$; its adjoint has the same matrix.
Consequently multiplication by $\phi^2$ sends every $s_F$ on either
side into the additive monoid of the opposite profile. Two profiles of
type I would require $\phi^2(1+\phi)=2+3\phi$ to be a sum of entries
of type I. The only possible summands with constant coefficient at most
two have equal constant and $\phi$ coefficients, which excludes that
sum. Two profiles of type II would require
$\phi^2(1+3\phi)=4+7\phi$ to be a sum of entries whose $\phi$
coefficients are all divisible by three. Thus exactly one shading has
type I.

On that shading, a minimum simple $F$ has internal end $F^*F$ of
dimension $2(1+\phi)^2=4+6\phi$. Subtracting the unit leaves
$3+6\phi$. Since $F$ is simple, the residual object has no unit constituent.
Among objects with that property, the unique self-dual object of this
dimension is $X_5$: two summands with $\phi$-coefficient three
would have to contribute constants one and two, and the latter
summand would have its distinct dual missing. Hence $\mathcal K$
is the module category of a connected separable algebra on
$1\oplus X_5$. Proposition~\ref{prop:x5-algebra} gives at most one
$\mathcal N$ with type I on the principal shading.
Theorem~\ref{thm:even-equivalence} exchanges the two rank-two
modules. Pullback by this exchange therefore interchanges the two
choices of shading for type I and gives at most one $\mathcal N$
for the other choice as well.

Proposition~\ref{prop:x5-rank-four} applied to the algebra of
Proposition~\ref{prop:x5-algebra} produces a rank-four module.
Its endpoint twist produces the second one, inequivalent by the
different profiles on the principal shading. Their duals are tensor
equivalent, and the rank is the squared norm of $(1,1,1,2,1,0,0)$.
\end{proof}

\section{The commutative rank-seven partner}\label{sec:ranktenalgebra}
Write $P=Y_{2132}$ and $Q=Y_{12321}$, using generator numbers $1,2,3$ for the successive adjacent transpositions. Both simples are self-dual. The minimum of the rank-ten graph has internal end $B=1\oplus P\oplus Q$.

\begin{theorem}\label{thm:tenalgebra}
There is exactly one connected separable algebra on $B$, up to isomorphism. It gives the unique rank-ten $\mathcal H$-module category. Its Morita dual is a rank-seven category with commutative Grothendieck ring.
\end{theorem}
\begin{proof}
Set $\alpha=\phi-1$ and $t=\sqrt\phi$. We specify the multiplication in the regular path model of \cite[\S\S4.3, 5.1, 6.1]{HL}. The vertices are permutations. A generator acting on either side moves to the adjacent permutation and, on a descent, also has a stationary output. Order the moving output first. List paths in execution order, exhausting all continuations of each choice before taking the next choice. Use the sequences $2132$ and $12321$ of left steps for $P$ and $Q$. Reversing these sequences gives the same two simple labels. On paths scale the unitary basis vectors by $(\sqrt\alpha)^{d}$ where $d$ counts strict descents. Every elementary left--right interchange has coefficient one in a one-dimensional endpoint block. In the two-dimensional block its matrix and its inverse are both
\[
  U'=\begin{pmatrix}\alpha&1\\ \alpha&-\alpha\end{pmatrix}.
\]
Indeed, the two paths through the block have respectively one strict descent and none. Conjugating the unitary matrix of \cite[(2.1), (4.3)--(4.4)]{HL} by the resulting diagonal change gives $U'$. One-dimensional interchanges preserve the descent count.

A row from a product of simples to a simple $u$ is indexed by its identity-starting paths ending at $u$. Such a row extends uniquely to a morphism: each product is a direct sum of reduced words, and the identity-starting evaluations of the simples are distinct one-dimensional graded spaces \cite[Lemma~6.1, Proposition~6.2 and Corollary~6.4]{HL}. The nonunit multiplication channels, with the paths within each entry ordered as above, are
\[
\begin{array}{c|ccc}
&1&P&Q\\\hline
PP&1&c&d\\
PQ&-&e&f\\
QP&-&g&h\\
QQ&1&l&(j,k,m)\end{array}
\qquad
\begin{array}{c|ccc}
&1&P&Q\\\hline
PP&1&1&t\\
PQ&-&t&\phi\\
QP&-&t&\phi\\
QQ&1&\phi&(-\alpha/t,t,-t)
\end{array}.
\]
Here a dash denotes a zero morphism space and the unit specifies all remaining products. The left table fixes notation and the right gives one multiplication.

For completeness we describe the associativity calculation. For each $i,j,k\in\{P,Q\}$, take each identity-starting path of $ijk$ ending in $1,P,Q$. To compute $i(jk)$, contract the initial $k,j$ path by the table, replace it by the unique reduced path for its output, then contract with the remaining $i$ path. To compute $(ij)k$, reach $k$ instead by its reduced right path from the identity. Move its steps across $j,i$ by successive elementary interchanges. Apply the $ij$ row at the identity, move the right steps back by inverse interchanges, then apply the final row. Naturality for the right action identifies this calculation with evaluation of $(ij)k$ at the identity. Subtraction gives $126$ coordinate equations with nonzero formal polynomials before normalizing the two scalar channels. The verifier \certfile{rank_ten_algebra.py}{\texttt{rank\_ten\_algebra.py}} generates all these equations. Substitution of the right-hand table makes every coordinate zero in $\mathbb Q[t]/(t^4-t^2-1)$.

To prove separability, project to the unit by $\varepsilon:B\to1$. The associative pairing $\varepsilon m_B$ is nondegenerate since its three self-dual blocks are nonzero. Let $b$ denote its inverse copairing. The corresponding Frobenius coproduct $\Delta$ satisfies $\Delta\eta=b$ \cite[Proposition~8]{FuSt}. The right $B$-linear endomorphism $m_B\Delta$ is a scalar because $\operatorname{Hom}(1,B)=\mathbb C$. Its scalar is $\varepsilon m_B b$, a sum of the three pivotal contractions. For either self-dual simple the contraction of a pairing with its inverse copairing is its positive pivotal dimension times its second-indicator sign. Hence the scalar is $1\pm\phi^4\pm\phi^5\ne0$, since $\phi^5>1+\phi^4$. Rescaling $\Delta$ splits multiplication as a bimodule map.

Conversely, in every connected separable multiplication on $B$ the pairing $\varepsilon m_B$ is nondegenerate. Its right ideal radical vanishes since $B_B$ is simple and the pairing is nonzero on the unit. Thus each scalar channel in the table is nonzero and can be normalized to one by independently rescaling $P$ and $Q$. In this normalization the $126$ equations use $57$ monomials and span a $51$-dimensional space over $\mathbb Q(\alpha)$. \certfile{rank_ten_algebra.py}{Exact row reduction} in the verifier places the following ten equations in their span:
\[
 c^2=1,\quad d=g,\quad e=g,\quad e^2=\phi,\quad
 cf=ch=cl=\phi,\quad dj=-\alpha,\quad dk=\phi,\quad dm=-\phi.
\]
They determine every coefficient up to the signs of $c$ and $d$. Changing the signs of the comparison maps on $P$ and $Q$ fixes the scalar channels and realizes these two sign changes independently. This proves uniqueness.

To see the rank directly, put $L_w=Y_w\otimes B$. Their $24\times24$ Gram matrix has entries $\dim\operatorname{Hom}_{\mathcal H}(Y_v^*Y_w,B)$. Counting the corresponding paths gives rank ten. On the ordered list
\[
  \varnothing,\ 1,\ 2,\ 3,\ 12,\ 13,\ 21,\ 23,\ 121,\ 123
\]
of words, the leading block is the identity except for $G_{8,10}=G_{10,8}=1$ and $G_{10,10}=2$ (one-based indices). The first nine free modules are distinct simples. The tenth is $L_{23}$ plus one new simple. All free modules lie in the span of these ten simples by the Gram rank; dominance of free modules proves that they exhaust the simples of $\mathcal H_B$. Every realization comes from its minimum and therefore from the multiplication just classified. Every nonzero entry of the corresponding central vector is one, so every irreducible representation of the complexified dual ring has degree one.
\end{proof}

\section{Simple dimensions and completion of the classification}\label{sec:finish}
For an indecomposable $\mathcal H$-module $\mathcal M$, let $n=\operatorname{rank}\mathcal M$ and let $\mathcal D$ be its Morita dual. In the table $u^{[k]}$ denotes $k$ copies of a dimension $u$; ordinary superscripts denote powers.
\begin{proposition}\label{prop:all-profiles}
The following table gives the entire simple dimension multiset of $\mathcal D$ for each of the seven Morita partners, indexed by the rank $n$ of its Hecke module.
\[
\begin{array}{ccl}
n&\operatorname{rank}\mathcal D&\multicolumn{1}{c}{\text{simple dimensions}}\\\hline
2&7&\text{the exceptional list \eqref{eq:dimensions}}\\
4&8&1^{[2]},\ (3+6\phi)^{[2]},\ (4+6\phi)^{[4]}\\
8&8&1,\ \phi^{[2]},\ (\phi^2)^{[2]},\ \phi^3,\ 4+8\phi,\ 8+12\phi\\
10&7&1,\ 2\phi,\ 2+4\phi,\ (3+4\phi)^{[2]},\ \phi^6,\ 6+10\phi\\
12&12&1,\ \phi^{[2]},\ \phi^2,\ 1+3\phi,\ \phi^4,\ (3+4\phi)^{[2]},\ (\phi^5)^{[2]},\ 4+7\phi,\ \phi^6\\
16&12&1^{[2]},\ (\phi^3)^{[2]},\ (2\phi^3)^{[4]},\ (2\phi^4)^{[4]}\\
24&24&\phi^{\ell(w)}\quad(w\in S_4).
\end{array}
\]
The two pairs of rows with respective dual ranks $8$ and $12$ are distinguished by the number of invertibles. The two rank-seven rows are distinguished by commutativity. Both candidate rows of dual rank $15$ are impossible.
\end{proposition}

\begin{proof}
For each of the nine multiplicity vectors $m$ of Proposition~\ref{prop:heckemorita}, form the residual Gram matrix $H$ of Theorem~\ref{thm:heckedual}. Greedily choose independent pivot rows $J$ in increasing order of $(H_{jj},j)$, put $G=H_{J,J}$ and $V=H_{*,J}G^{-1}$. In every case $H=VGV^{\mathsf t}$ and the rows of $V$ on dual labels agree. A nonunit column is $Vv$ with integral pivot vector $v\ge0$. Its dimension $d(v)$ and second indicator $f(v)$ are obtained by applying the row functionals $S_{0i}$ and $\theta_i^2 S_{0i}$ to $Vv$, respectively. We require $Vv\ge0$, $d(v)\ge1$, and $f(v)\in\{0,1,-1\}$. Columns with $f(v)=0$ have even multiplicity, as they come in identical dual pairs.

For reproducibility, enumerate integer vectors $0\le v_j\le\lfloor\sqrt{G_{jj}}\rfloor$ and discard $v=0$. Give a vector weight $w=2$ if $f(v)=0$ and $w=1$ otherwise. Discard it if $wv^{\mathsf t}G^{-1}v>1$, since $G-wvv^{\mathsf t}$ must be positive semidefinite. Enumerate multisets of the remaining weighted vectors with $\sum wvv^{\mathsf t}=G$ and $\sum w=m\cdot m-1$. This yields the following counts up to column permutation:
\[
\begin{array}{c|rrrrrrrrr}
(a,c)&(0,0)&(0,1)&(0,2)&(0,3)&(1,0)&(1,1)&(1,2)&(2,0)&(2,1)\\\hline
\#&19&4&9&0&28&1&5&1&1.
\end{array}
\]
For instance, in case $(0,3)$ the pivots are $(9,4,15)$ and
\[
G=\begin{pmatrix}3&3&1\\3&6&5\\1&5&19\end{pmatrix}.
\]
Writing $v=(r,s,t)$, the indicator is $s$ and a row of $V$ requires $2r-s+2t\ge0$. There are three $(r,s)=(1,1)$, three $(0,1)$ and eight $(0,0)$ columns. In the first group the $t$'s are $0,0,1$. In the second they are positive with sum four, hence $1,1,2$. The last group consists of four equal pairs with positive $t$; their total contribution to $\sum t^2$ must be $12$. Four positive squares cannot sum to six. In case $(0,1)$ all four factorizations contain a self-dual simple of dimension $\phi$, the unit is the only invertible, and all nonunit dimensions are at least $\phi$. The Fibonacci matching argument of Theorem~\ref{thm:heckedual} forces even rank, contrary to $15$.

In case $(0,2)$ discard any factorization in which $d_x^2-1$ fails to be a nonnegative sum of nonunit dimensions, or in which a self-dual $\phi$-simple fails the matching test of Theorem~\ref{thm:heckedual}. For the latter test the unit is the unique invertible in every factorization. If there are two such simples, require a simple of dimension $\phi^2$ as well. Only the displayed profile survives.

For $(1,0)$ and $(1,2)$ impose the fusion identities on each candidate restriction matrix $L$, with its unit column restored. Write $B_i=\sum_x L_{ix}x$ and let $N_{ij}^k$ be the central fusion coefficients computed from $S$ by Verlinde's formula. Introduce the nonnegative integers $t_{xyz}=[xy:z^*]$. Impose cyclic invariance, $t_{xyz}=t_{z^*y^*x^*}$, $t_{1xy}=\delta_{x,y^*}$ and the identities
\[
 d_xd_y=\sum_z t_{xyz^*}d_z,\qquad
 B_i x=x B_i,\qquad B_i B_j=\sum_k N_{ij}^k B_k.
\]
All are linear equations with integer coefficients after expanding in the simple basis and in $1,\phi$. They suffice to exclude every dimension multiset other than the one displayed in each row. The accompanying \certfile{morita_profiles.py}{\texttt{morita\_profiles.py}} checks these exclusions by elimination over finite fields, integer row operations and enumeration of bounded integer solutions. The bound $0\le t_{xyz}\le 2048$ is valid because $t_{xyz}\le d_xd_y\le D<2048$. For an equation $\sum_j b_j t_j=c$, bounding all terms but one gives a smaller integer interval for that variable. Once interval reduction stops, split the smallest nonconstant interval and repeat. This procedure is exhaustive. The remaining rows follow either from the single factorization or from Theorem~\ref{thm:heckedual}. Finally the vector $(1,1)$ has only ones on its support, so all irreducible representations of the complexified rank-seven ring in this row have degree one.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:classification} and~\ref{thm:main}]
Section~\ref{sec:witness} constructs the Morita equivalence with $\mathcal H$. Every category in this Morita class occurs as the dual of an indecomposable $\mathcal H$-module category. Proposition~\ref{prop:heckemorita} leaves nine module ranks. Theorem~\ref{thm:based-list} and Proposition~\ref{prop:all-profiles} exclude ranks $18$ and $6$. Proposition~\ref{prop:parabolic-modules} counts the modules of ranks $8,12,16,24$. Theorems~\ref{thm:exact-two}, \ref{thm:rank-four-count} and \ref{thm:tenalgebra} count those of ranks $2,4,10$. In increasing order of module rank the counts are $2,2,2,1,1,2,1$.

Theorem~\ref{thm:brpic} identifies tensor equivalence of duals with the endpoint-exchange action. It exchanges the two exceptional modules (Theorem~\ref{thm:even-equivalence}), the two modules from $1\oplus X_5$ (Theorem~\ref{thm:rank-four-count}), and the two adjacent-parabolic modules at each of ranks eight and sixteen. The three singletons have module ranks $10,12,24$. This gives the seven representatives of Table~\ref{tab:census}. Their ranks, their numbers of invertibles and, at rank seven, commutativity distinguish their based rings. The equivalence of even parts follows from Theorem~\ref{thm:even-equivalence}. The equivalence of centers follows from categorical Morita equivalence \cite[Theorem~8.12.3]{EGNO}.
\end{proof}

\appendix
\section{The multiplication on the central object}\label{sec:multiplication}
We now specialize to the unitary principal even category $\mathcal C_*$ and work in its unitary modular center. Put $U=Z_9$, $A=1\oplus U$, and $d=\FPdim U=8+12\phi$. Write $c$ for the braiding, $\alpha=\alpha_{U,U,U}$ for the associator from $(U\otimes U)\otimes U$ to $U\otimes(U\otimes U)$, and $V=\operatorname{Hom}(U^2,U)$.

\begin{proposition}\label{prop:central-traces}
Every unital multiplication on $A$ commutes with its braiding. The cyclic pivotal rotation of the three $U$-legs on $\operatorname{Hom}(1,U^{\otimes3})$ is the identity.
\end{proposition}
\begin{proof}
Let $N_{rs}^j=[Z_rZ_s:Z_j]$, $q_r=S_{0r}$, and write $\theta_r$ for the twist of $Z_r$. For $k=0,9$, the trace $t_k$ of postcomposition with $c_{U,U}$ on $\operatorname{Hom}(Z_k,U^2)$ and the third Frobenius--Schur indicator of $U$ are
\begin{align*}
 t_k &=\sum_{r,s} N_{rs}^{9}S_{rk}q_s
                  (\theta_s/\theta_r)^2, &
 \nu_3(U)&=\sum_{r,s} N_{rs}^{9}q_rq_s (\theta_r/\theta_s)^3 .
\end{align*}
The first formula is \cite[Proposition~2.3, Eq.~(1)]{GR}, using $\theta_9=1$. Both columns $k$ used here are real since $Z_k$ is self-dual. The second formula is \cite[Theorem~7.5 and Remark~7.6]{NgS}. To evaluate the sums, use the Verlinde formula
$N_{rs}^{9}=\sum_j S_{rj}S_{sj}\overline{S_{9j}}/q_j$
with the \certfile{modular_datum.json}{matrix entries in the sixtieth cyclotomic field}. \certfile{verify_self_braiding.py}{Substitution} gives
\[
 (60^2 t_0,\,60^2 t_9,\,60^2\nu_3(U))=(3600,7200,7200).
\]
Balancing gives $c_{U,U}^2f=(\theta_k/\theta_9^2)f=f$ on each of the two spaces. Their dimensions are $1,2$, equal to the respective traces, so $c_{U,U}$ fixes every map into $U^2$ from $1$ or $U$. Unitarity gives the same assertion for all maps in the opposite direction. On the other three summands of $A\otimes A$, commutativity follows from the unit identities. Finally, cyclic rotation on $\operatorname{Hom}(1,U^{\otimes3})$ has order dividing three and trace $\nu_3(U)$ \cite[Definition~3.1 and Theorem~5.1]{NgPiv}. The space has dimension $[U^2:U]=2$, hence rotation acts as the identity.
\end{proof}

Since $\theta_U=1$ and $t_0=1$, its second indicator is $+1$ \cite[\S2, before Remark~2.2]{GR}. Choose a standard self-dual cup and cap, denoted by $q:1\to U^2$ and $p:U^2\to1$, so the two snake identities hold and $pq=d\operatorname{id}_1$. We take the inclusion $1\to A$ as unit. Up to an automorphism of the summand $U$, a multiplication with nonzero component to $1$ on $U^2$ has the form
\[
 m|_{U^2}=(p,t),\qquad t\in V .
\]
Indeed, an automorphism acting by $z\ne0$ on $U$ scales the scalar-output component by $z^{-2}$ and the $U$-output component by $z^{-1}$.

\begin{proposition}\label{prop:associativity}
The category $\mathcal C_*$ is Morita equivalent to $\mathcal H$ if and only if some $t\in V$ satisfies the equation
\begin{equation}\label{eq:central-associativity}
 t(t\otimes\operatorname{id}_U)-t(\operatorname{id}_U\otimes t)\alpha
 = (\operatorname{id}_U\otimes p)\alpha-(p\otimes\operatorname{id}_U).
\end{equation}
Any solution gives a connected \'etale algebra on $A$.
\end{proposition}
\begin{proof}
If $m:A^2\to A$ gives a connected \'etale algebra, then $A$ is a simple right $A$-module. Indeed, the right module category is semisimple and $\operatorname{End}_A(A)\cong\operatorname{Hom}(1,A)$ is one-dimensional. A zero component $U^2\to1$ would make $U\subset A$ a proper nonzero right ideal. Thus the preceding normalization is available.

Conversely, give $A$ its unital multiplication with $m|_{U^2}=(p,t)$. Proposition~\ref{prop:central-traces} gives commutativity. Associativity needs to be checked only on $U^{\otimes3}$. Its component with target $1$ states that
\[
 p(t\otimes\operatorname{id}_U)=p(\operatorname{id}_U\otimes t)\alpha .
\]
Under the chosen self-duality these are cyclic rotations of the same trivalent form. Rotation on $\operatorname{Hom}(U^{\otimes3},1)$ is the identity by Proposition~\ref{prop:central-traces} and duality. The component with target $U$ is exactly \eqref{eq:central-associativity}.

It remains to prove separability of an associative multiplication of this form. Let $\varepsilon:A\to1$ project onto the first summand. The invariant pairing $g=\varepsilon m$ has blocks $\operatorname{id}_1$ and $p$. Its inverse copairing $b:1\to A^2$ has blocks $\operatorname{id}_1$ and $q$, so $gb=1+d$. A nondegenerate invariant pairing defines a Frobenius coproduct $\Delta$ with $\Delta\eta=b$, where $\eta$ is the unit \cite[Proposition~8]{FuSt}. Thus $m\Delta$ is an $A$-bimodule endomorphism of $A$. A right module endomorphism is determined by its value on the unit, and $\operatorname{Hom}(1,A)=\mathbb C\eta$. Therefore $m\Delta$ is scalar. Applying $\varepsilon(-)\eta$ gives the scalar $gb=1+d$, and $(1+d)^{-1}\Delta$ is the required bimodule section. Corollary~\ref{cor:smallcentralmorita} proves the equivalence.
\end{proof}

The target in \eqref{eq:central-associativity} has dimension $12$. Indeed, Verlinde's formula gives $U^2=Z_0\oplus Z_4\oplus2Z_9\oplus2Z_{10}\oplus Z_{15}\oplus Z_{17}$, and rigidity identifies the dimension of the target with $\dim\operatorname{End}(U^2)$. The right hand side of \eqref{eq:central-associativity}, denoted by $K$, is nonzero, since contraction with $q$ on the first pair of legs gives $(1-d)\operatorname{id}_U$. Let $Q(t)$ denote the left hand side. In a basis $t_1,t_2$ of $V$, put
\[
 Q_{11}=Q(t_1),\quad Q_{22}=Q(t_2),\quad
 Q_{12}=Q(t_1+t_2)-Q(t_1)-Q(t_2).
\]
Thus the test is to solve the simultaneous equations
\[
 aQ_{11}+bQ_{12}+cQ_{22}=K,\qquad ac=b^2.
\]
Indeed, $t=xt_1+yt_2$ gives $(a,b,c)=(x^2,xy,y^2)$, and every nonzero point on $ac=b^2$ over $\mathbb C$ has this form. Theorem~\ref{thm:main} and Corollary~\ref{cor:smallcentralmorita} imply that these equations have a solution for $\mathcal C_*$. The construction in Section~\ref{sec:witness} takes place in $\mathcal C_*$ itself and uses the criterion of Theorem~\ref{thm:plain-small-algebra}.

\section{A change of odd generator in the flat connection}\label{sec:second-generator}
The equivalence of even parts in Theorem~\ref{thm:even-equivalence} can also be seen inside the subfactor. The odd part contains two simples of dimension $\phi^2$. Write $b$ for the basic bimodule (vertex $14$) and $b'$ for the other (vertex $17$). Their dual vertices are $21$ and $24$. The two minima in profile II of Theorem~\ref{thm:exact-two} have internal ends $1+X_1$ and $1+X_2$. Each of $X_1,X_2$ individually generates the even category under summands, as follows from the \certfile{candidate.json}{fusion table}. Hence $b'$ and its dual generate the same two-object tensor category as $b$ and its dual.

\begin{proposition}
Replacing $b$ by $b'$ gives a flat connection isomorphic, after exchange of the two even roots and a change of path bases, to the \certfile{connection57.json}{original connection}. In particular the resulting equivalence carries the principal basic odd simple to the other minimal odd simple on the opposite shading.
\end{proposition}
\begin{proof}
Horizontal and vertical edges encode tensor multiplication on opposite sides, and the crossing exchanges the two orders. In the regular two-object category we may change either generating edge by projecting onto the summand for the desired word. The recursion of Section~\ref{sec:witness} appends a horizontal edge, transports the root projection and restricts the crossing to its image. Apply it to the following paths, one from each root:
\[
 (0,14,2,15,1,16,6,17),\qquad (7,21,8,22,9,26,11,24).
\]
This gives the crossing for the new horizontal generator against the old vertical one. Exchange axes, replacing each cell $(x,y,z,v;D,E)$ by $(x,v,z,y;E,D)$, with $E$ the inverse entry at transposed indices. Apply the same recursion to
\[
 (0,21,2,22,1,23,5,24),\qquad (7,14,8,15,9,19,12,17)
\]
and exchange axes back. These projections are the indicated simple summands: at every prefix the root row is a single copy of the selected endpoint, and transport extends the projection on the regular bimodule. Equivalently the left and right multiplication functors commute, and projecting the two words realizes their simple summands in this same bicategory. All four terminal crossings have multiplicity-free edges.

In the numerical labeling of Section~\ref{sec:witness}, the required permutation sends vertices $0$ through $27$, in order, to
\[
\begin{gathered}
7,9,13,8,10,11,12,0,3,1,4,5,6,2,\\
24,22,23,21,25,26,27,17,15,16,14,18,19,20 .
\end{gathered}
\]
Pull the new entries $D',E'$ back by this permutation. The verifier
\certfile{second_generator.py}{\texttt{second\_generator.py}} checks $D'E'=DE$ and solves, over $\mathbb Q(\phi,i)$, the directed edge equations
\[
 D'/D=t_{xy}t_{yz}/(t_{xv}t_{vz})
\]
for all $228$ oriented entries. It eliminates $83$ edge scales at unit exponents, sets free scales to one, and checks all original equations by back substitution. Thus direct and inverse crossings agree in the resulting path bases. Relabeling vertices and rescaling path bases give isomorphic flat intertwiner spaces and preserve composition, tensor product and projection onto summands. Since both choices generate, this identifies the two rooted tensor constructions.
\end{proof}

\section*{Data availability}
\addcontentsline{toc}{section}{Data availability}
The repository at \url{https://github.com/sebastienpalcoux/morita-fib-hecke-a3}
contains the \repofile{Morita_Classification.tex}{\LaTeX{} source},
data and \certdir{verification programs}.
The \repofile{README.md}{README} gives the commands to
\certfile{modular_datum.py}{verify the modular datum} and reproduce the calculations.
The \certfile{candidate.json}{fusion rules},
\certfile{modular_datum.json}{modular datum} and
\certfile{connection57.json}{flat connection} come from the
\ranksevendata{rank-seven classification}~\cite{Rank7}.
The \certfile{h4_rank_bound.py}{diagram-extension test} uses the
\certfile{h4_rank_bound.json}{entries} of \cite[Appendix~A]{Tang}.

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
Zhengwei Liu was supported by the Beijing Natural Science Foundation
(Key Program Grant~Z220002 and Grant~Z221100002722017).
Sebastien Palcoux was supported by the National Natural Science
Foundation of China (Grant~12471031).

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textsc{H.~He, Department of Mathematics, Tsinghua University, Beijing, China}\\
\emph{Email address:} \href{mailto:hhx22@mails.tsinghua.edu.cn}{\nolinkurl{hhx22@mails.tsinghua.edu.cn}}

\medskip
\textsc{Z.~Liu, Yau Mathematical Sciences Center and Department of Mathematics,
Tsinghua University, and Beijing Institute of Mathematical Sciences and
Applications, Beijing, China}\\
\emph{Email address:} \href{mailto:liuzhengwei@mail.tsinghua.edu.cn}{\nolinkurl{liuzhengwei@mail.tsinghua.edu.cn}}

\medskip
\textsc{S.~Palcoux, Beijing Institute of Mathematical Sciences and Applications,
Huairou~District, Beijing, China}\\
\emph{Email address:} \href{mailto:sebastienpalcoux@gmail.com}{\nolinkurl{sebastienpalcoux@gmail.com}}
\end{minipage}

\end{document}